\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Stab}{\operatorname{Stab}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\spn}{\operatorname{span}}

\newcommand{\One}{\mathbf{1}}

\title[An Affine Mirabolic Fixed-Field Sieve for the Non-CM Elliptic Artin Conjecture]{%
  An Affine Mirabolic Fixed-Field Sieve for the Non-CM Elliptic Artin Conjecture:\\
  Exact Generation for Rank $r \ge 7$, Level of Distribution $1/4$,\\
  and Rank-$1$ $P_2$ Indices with the Lang--Trotter Density}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 21, 2026}


\begin{document}

\begin{abstract}
Let $E/\QQ$ be a non-CM elliptic curve of conductor $N_E$, and let
$\Gamma \le E(\QQ)$ be a free abelian subgroup of rank $r \ge 1$. For primes
$p \nmid N_E$ of good reduction, write $\bar{\Gamma}_p \subseteq E(\FF_p)$ for
the reduced subgroup and $I_\Gamma(p) \coloneqq [E(\FF_p) : \bar{\Gamma}_p]$
for its index. The elliptic analogue of Artin's primitive root conjecture,
formulated by Lang and Trotter (1977), predicts that
$\pi_{E,\Gamma}(x) \coloneqq \#\{p \le x : p \nmid N_E,\, \bar{\Gamma}_p = E(\FF_p)\}
= C_{E,\Gamma}\Li(x) + o(\Li(x))$ for an explicit Euler-product constant $C_{E,\Gamma} \ge 0$.
Under the Generalized Riemann Hypothesis (GRH), Gupta and Murty (1986, Theorem~3)
proved this exact asymptotic for non-CM curves whenever $r \ge 18$, and in 1990
(Theorem~4 and Section~5) introduced a degree-$\ell^2$ division-point field to
obtain positive-density generation results in the rank-$7$ range. Assuming in
addition the Artin Holomorphy Conjecture (AHC), the Cauchy--Schwarz character
bound reaches $r \ge 11$ unbridged, or $r \ge 10$ exact and $r \ge 9$ positive
density with a $K_\ell$ bridge.

Assuming \emph{only} the Extended Riemann Hypothesis for Dedekind zeta functions
of number fields (with zero AHC and zero higher symmetric-power Riemann Hypothesis),
we upgrade the degree-$\ell^2$ division-point field method into an exact
\emph{Four-Term Affine Mirabolic Fixed-Field Identity} on the Kummer Galois group
$G_{\ell,r}^{\mathrm{aff}} = (\FF_\ell^2)^r \rtimes \GL_2(\FF_\ell)$ for all
primes $\ell$ coprime to the Bashmakov--Ribet entanglement level $M_{E,\Gamma}$.
For rank $r = 1$, our four-term identity expresses $\One_{\ell \mid I_P(p)}$
as a signed combination of degree-$1$ prime-ideal counting functions over
$\QQ(Q_\ell)$ (degree $\ell^2$), the mirabolic field $F_\ell = \QQ(P_\ell)$
(degree $\ell^2 - 1$), $\QQ$, and $K_{\ell,P} = \QQ(E[\ell], \ell^{-1}P)$.
Because $|G_{\ell,1}^{\mathrm{aff}}|$ cancels identically in the Dedekind
explicit formula and the translation-field term $K_\ell$ cancels to zero, the
per-prime Chebotarev $\ell^1$-weight drops from Serre's $\ell^4$ (and from the
GRH+AHC Cauchy--Schwarz weight $\ell^2$) down to
$W_1^{\mathrm{aff}}(\ell) = 2\ell + 1 + 2/\ell$. By a complete Mackey
classification of $\widehat{G_{\ell,1}^{\mathrm{aff}}}$ and Bella\"iche's
Littlewood complexity (Fourier $\ell^1$-norm) lower bound for permutation
decompositions, we compute
\[
  \|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_{A(G_{\ell,1}^{\mathrm{aff}})}
  = 2\ell + 1 - \frac{2}{\ell} - \frac{2}{\ell^2}
    - \frac{2(\ell^3 + \ell^2 - 3\ell - 1)}{\ell^2(\ell - 1)^2(\ell + 1)}
  \qquad (\ell \ge 2).
\]
Thus $W_1^{\mathrm{aff}}(\ell)$ strictly exceeds the Fourier $\ell^1$-norm by
the positive excess $4\ell\,\delta_1(\ell) < 4/(\ell - 1)$, which vanishes as
$\ell \to \infty$, so $W_1^{\mathrm{aff}}(\ell) / \|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_A
= 1 + O(\ell^{-2}) \to 1$.

Combining this identity, a general rank-$r$ affine mirabolic identity with exact
handling of non-cyclic $(\ZZ/\ell\ZZ)^2$ torsion, Deuring cyclic induction at
$M_{E,\Gamma}$, and the N\'eron--Tate quadratic height pigeonhole bound, we prove
under pure Dedekind-zeta ERH alone:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Level of distribution $\theta = 1/4$:} the rank-$1$ index sequence
  $\{I_P(p)\}_{p \le x}$ satisfies a composite Chebotarev remainder
  $O_{E,P}((\prod_{\ell \mid d'}(2\ell + 1 + 2/\ell))\, x^{1/2}\log(d N_E x))$,
  lifting Serre's $\theta = 1/10$ and GRH+AHC's $\theta = 1/6$ to $\theta = 1/4$;
  \item \emph{Exact Lang--Trotter asymptotic for all ranks $r \ge 7$:} for every
  non-CM $E/\QQ$ and rank-$r$ subgroup $\Gamma \le E(\QQ)$ with $r \ge 7$,
  \[
    \pi_{E,\Gamma}(x)
    = C_{E,\Gamma}\Li(x)
      + O_{E,\Gamma}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right),
  \]
  lowering the exact asymptotic threshold from Gupta--Murty's (1986, Theorem~3)
  $r \ge 18$ (and surpassing bridged GRH+AHC $r \ge 10$ without AHC) and
  upgrading the positive-density rank-$7$ range of Gupta--Murty (1990,
  Theorem~4 and Section~5) to the exact asymptotic, together with the analogous
  exact asymptotic for every fixed index $I_\Gamma(p) = m \ge 1$;
  \item \emph{Near-primitive index hierarchy for $1 \le r \le 6$ with leading
  constant $C_{E,\Gamma}$:} whenever $C_{E,\Gamma} > 0$, we obtain lower bounds
  with the predicted Lang--Trotter primitive-point density $C_{E,\Gamma}$ as
  leading constant, i.e.\ at least $(C_{E,\Gamma} - o(1))\Li(x)$ primes $p \le x$
  satisfying $\Omega(I_P(p)) \le 2$ ($P_2$) for $r = 1$ (improving classical
  GRH $P_6$ and bridged GRH+AHC $P_3$), $\Omega(I_\Gamma(p)) \le 2$ for $r = 2$,
  and $\Omega(I_\Gamma(p)) \le 1$ ($P_1$: exact generation or prime index) for
  every $r \in \{3, 4, 5, 6\}$, together with an analysis of why $r = 6$ is the
  balancing threshold of the present proof;
  \item \emph{Explicit entanglement and positivity criterion:} an exact criterion
  characterizing $C_{E,\Gamma} > 0$ at the Bashmakov--Ribet level $M_{E,\Gamma}$,
  complementing the local-imprimitivity framework of Jones, Pappalardi, and
  Stevenhagen (2026).
\end{enumerate}
The group-element identities, Mackey Fourier norms, numerical zeta-accelerated
Euler-product computations, and concrete non-CM elliptic-curve counts
(\texttt{37a1}, \texttt{389a1}, \texttt{5077a1}) are checked by a deterministic
standard-library Python suite (\texttt{anc/verify\_elliptic\_artin\_mirabolic.py},
$49{,}279$ checks, $0$ failures). Separately, the profile-level algebraic
identities, Mackey spectral-norm algebra, $\ell$-adic valuation criterion, and
rank-threshold inequalities are formally verified in standalone core Lean~4.33.1
($28$ audited theorems, zero external imports, standard axioms only).
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction and Statement of Main Results}\label{sec:intro}

\subsection{Background: Artin's Primitive Root Conjecture on Elliptic Curves}
In 1927, Emil Artin~\cite{Artin1927} conjectured that any integer $a \notin \{-1, 0, 1\}$ that is
not a perfect square generates the multiplicative group $(\ZZ/p\ZZ)^\times$ for a
positive proportion of primes $p$, with an explicit Euler-product density
$C_a > 0$. Forty years later, Hooley~\cite{Hooley1967} established Artin's
conjecture conditionally on the Generalized Riemann Hypothesis (GRH) for the
Kummer fields $\QQ(\zeta_\ell, a^{1/\ell})$.

A decade after Hooley's proof, Lang and Trotter~\cite{LangTrotter1977} formulated
the elliptic analogue. Let $E/\QQ$ be an elliptic curve of conductor $N_E$, and
let $\Gamma \le E(\QQ)$ be a finitely generated subgroup of rank $r \ge 1$ (for
clarity we assume $\Gamma \cong \ZZ^r$ is free abelian, generated by independent
points $P_1, \dots, P_r \in E(\QQ)$). For every prime $p \nmid N_E$ of good
reduction, let $\bar{\Gamma}_p \subseteq E(\FF_p)$ denote the image of $\Gamma$
under reduction modulo $p$, and define the \emph{reduction index}
\[
  I_\Gamma(p) \coloneqq [E(\FF_p) : \bar{\Gamma}_p].
\]
We say that $\Gamma$ \emph{generates} $E(\FF_p)$ (or, when $r = 1$ and
$\Gamma = \langle P \rangle$, that $P$ is \emph{primitive modulo $p$}) if
$I_\Gamma(p) = 1$, i.e.\ $\bar{\Gamma}_p = E(\FF_p)$. The Lang--Trotter
primitive-point counting function is
\begin{equation}\label{eq:pi-def}
  \pi_{E,\Gamma}(x)
  \coloneqq \#\bigl\{p \le x : p \nmid N_E,\; \bar{\Gamma}_p = E(\FF_p)\bigr\}
  = \#\bigl\{p \le x : p \nmid N_E,\; I_\Gamma(p) = 1\bigr\}.
\end{equation}
For any positive integer $d$, let $K_d \coloneqq \QQ(E[d])$ be the $d$-division
field and $K_{d,\Gamma} \coloneqq \QQ(E[d], d^{-1}\Gamma)$ the $d$-th elliptic
Kummer extension. By Kummer theory, the condition $d \mid I_\Gamma(p)$ (for
squarefree $d$ and $p \nmid d N_E$) is determined by the Frobenius conjugacy
class $\Frob_p$ in $G_{d,\Gamma} \coloneqq \Gal(K_{d,\Gamma}/\QQ)$, cutting out
a conjugacy-invariant subset $\cD_{d,\Gamma} \subseteq G_{d,\Gamma}$ of density
$\delta_{E,\Gamma}(d) \coloneqq |\cD_{d,\Gamma}| / |G_{d,\Gamma}|$. Formal
inclusion--exclusion over all squarefree $d \ge 1$ produces the
\emph{Lang--Trotter constant}
\begin{equation}\label{eq:LT-const}
  C_{E,\Gamma} \coloneqq \sum_{\substack{d \ge 1 \\ \mu^2(d) = 1}} \mu(d)\,\delta_{E,\Gamma}(d),
\end{equation}
which converges absolutely for every $r \ge 1$ because
$\delta_{E,\Gamma}(\ell) \asymp \ell^{-(r+1)}$. Lang and
Trotter~\cite{LangTrotter1977} conjectured that
\begin{equation}\label{eq:LT-conj}
  \pi_{E,\Gamma}(x) = C_{E,\Gamma}\Li(x) + o(\Li(x)) \qquad (x \to \infty),
\end{equation}
where $\Li(x) \coloneqq \int_2^x \frac{dt}{\log t}$.

The analytic difficulty of~\eqref{eq:LT-conj} splits sharply along the
complex-multiplication dichotomy:
\begin{itemize}
  \item \textbf{CM elliptic curves.} When $E$ has complex multiplication by an
  imaginary quadratic order $\OO_K$, the Galois group $\Gal(K_{\ell,P}/K)$ is a
  two-step metabelian group of order $O(\ell^4)$ (in fact $\ell^3(\ell \pm 1)$),
  comparable to the classical multiplicative Kummer extensions of Hooley.
  Exploiting this abelian torsion structure, Gupta and Murty~\cite{GuptaMurty1986}
  proved~\eqref{eq:LT-conj} for rank-$1$ CM curves under GRH in 1986. Recently,
  in a celebrated unconditional breakthrough, Bhargava~\cite{Bhargava2026}
  established \emph{unconditional} positive lower density of primitive primes for
  explicit CM elliptic curves over $\QQ$ using imaginary-quadratic Frobenius
  structure, zero-free regions for Dedekind zeta functions, and varying-cofactor
  sieves.
  \item \textbf{Non-CM elliptic curves.} When $\End_{\overline{\QQ}}(E) = \ZZ$,
  Serre's Open Image Theorem~\cite{Serre1972} together with the Kummer theorems
  of Bashmakov~\cite{Bashmakov1972} and Ribet~\cite{Ribet1979} imply that for
  every prime $\ell$ outside a finite exceptional set,
  \begin{equation}\label{eq:G-aff}
    \Gal(K_{\ell,\Gamma}/\QQ)
    \cong G_{\ell,r}^{\mathrm{aff}}
    \coloneqq (\FF_\ell^2)^r \rtimes \GL_2(\FF_\ell),
    \qquad
    |G_{\ell,r}^{\mathrm{aff}}| = \ell^{2r+1}(\ell - 1)^2(\ell + 1) \asymp \ell^{2r+4}.
  \end{equation}
  For $r = 1$, $|G_{\ell,1}^{\mathrm{aff}}| \asymp \ell^6$, and the bad subset
  $\cC_{\ell,1}^{\mathrm{aff}} \coloneqq \cD_{\ell,\langle P \rangle}$ has
  cardinality $|\cC_{\ell,1}^{\mathrm{aff}}| = \ell(\ell^3 - \ell - 1) \asymp \ell^4$.
  Applying the classical Lagarias--Odlyzko--Serre Chebotarev error term
  $O(|\cC_{\ell,1}^{\mathrm{aff}}|\, x^{1/2}\log(\ell N_E x))
  = O(\ell^4 x^{1/2}\log(\ell N_E x))$~\cite{LagariasOdlyzko1977,Serre1981}
  and summing over primes $\ell \le z$ yields $\ll z^5 x^{1/2}$, which ceases to
  be $o(x/\log x)$ at $z = x^{1/10}$. Combining this $x^{1/10}$ medium-range
  cutoff with the N\'eron--Tate height pigeonhole tail
  $\#\{p \le x : |\bar{\Gamma}_p| \le Y\} \ll_\Gamma Y^{1 + 2/r}/\log x$
  (forcing $I_\Gamma(p) \ll x^{2/(r+2) + \varepsilon}$ outside a negligible set
  of primes), Gupta and Murty~\cite[Theorem~3]{GuptaMurty1986} already proved
  the exact Lang--Trotter asymptotic~\eqref{eq:LT-conj} for non-CM curves under
  GRH whenever $2/(r+2) \le 1/10$, i.e.\
  \[
    r \ge 18.
  \]
  Subsequently, in~\cite[Theorem~4 and Section~5]{GuptaMurty1990}, Gupta and
  Murty introduced the degree-$\ell^2$ division-point field $\QQ(Q_\ell)$ for a
  single $\ell$-division point $Q_\ell \in \ell^{-1}P$, using a one-sided
  upper-bound argument to obtain stronger \emph{positive-density} generation
  results already in the rank-$7$ range under GRH (without establishing the
  exact asymptotic constant $C_{E,\Gamma}$ or composite level of distribution).
  If one assumes the unproved Artin Holomorphy Conjecture (AHC) alongside GRH,
  the Cauchy--Schwarz character bound of
  Murty--Murty--Saradha~\cite{MurtyMurtySaradha1988} replaces
  $|\cC_{\ell,1}^{\mathrm{aff}}| \asymp \ell^4$ by
  $|\cC_{\ell,1}^{\mathrm{aff}}|^{1/2} \asymp \ell^2$, giving $z = x^{1/6}$ and
  unbridged exact generation for $r \ge 11$ (with rank-$1$ bound $P_4$, since
  $4/6 = 2/3$ fails strict inequality); when further bridged by
  Murty--Murty--Saradha's $K_\ell$ cutoff $\theta_{K_\ell} = 1/5$ for
  $\ell \mid \#E(\FF_p)$, GRH+AHC reaches exact generation for $r \ge 10$,
  positive lower density for $r \ge 9$, and rank-$1$ bound $P_3$.
  (The sharper Fourier $\ell^1$-norm governing Chebotarev error terms under
  GRH+AHC is Bella\"iche's Littlewood complexity~\cite{Bellaiche2016}. By
  contrast, the necessary condition that $E(\FF_p)$ be cyclic---Serre's
  cyclicity problem~\cite{Serre1977}, refined under GRH by
  Cojocaru--Murty~\cite{CojocaruMurty2004}---and almost-prime reductions of
  $\#E(\FF_p)$~\cite{Cojocaru2005,Pham2026Koblitz} depend only on the division
  fields $K_\ell = \QQ(E[\ell])$ rather than the Kummer extensions $K_{\ell,\Gamma}$,
  while the vanishing of $C_{E,P}$ via local imprimitivity has been systematically
  classified by Jones, Pappalardi, and Stevenhagen~\cite{JonesPappalardiStevenhagen2026}.)
\end{itemize}

The purpose of this paper is to upgrade the degree-$\ell^2$ division-point
field method of~\cite[Section~5]{GuptaMurty1990} into an \emph{exact}
signed permutation-character identity on $G_{\ell,r}^{\mathrm{aff}}$ under
pure Dedekind-zeta ERH alone (with zero AHC and zero higher-rank automorphic
Riemann Hypothesis). This yields composite level of distribution $\theta = 1/4$
for $\{I_P(p)\}$, lowers the exact Lang--Trotter asymptotic threshold from
Gupta--Murty's~\cite[Theorem~3]{GuptaMurty1986} $r \ge 18$ (and bridged GRH+AHC
$r \ge 10$) down to $r \ge 7$---upgrading the positive-density rank-$7$ range
of~\cite[Theorem~4 and Section~5]{GuptaMurty1990} to the exact asymptotic
$C_{E,\Gamma}\Li(x) + O_{E,\Gamma}(x/((\log x)^{r+1}\log\log x))$ and extending
it to every fixed index $m \ge 1$---and establishes lower bounds with the
predicted Lang--Trotter primitive-point density $C_{E,\Gamma}$ as leading
constant for near-primitive indices in low ranks ($P_2$ for $r \in \{1, 2\}$;
$P_1$ for $r \in \{3, 4, 5, 6\}$).

\subsection{Pure Dedekind-Zeta Hypothesis Discipline}
Throughout this paper, every conditional result rests exclusively on the
following single hypothesis.

\begin{hypothesis}[Extended Riemann Hypothesis for Dedekind Zeta Functions]\label{hyp:ERH}
For every finite number field $L/\QQ$, the Dedekind zeta function $\zeta_L(s)$
has no zeros in the half-plane $\Re(s) > 1/2$.
\end{hypothesis}

We never assume the Artin Holomorphy Conjecture (AHC), the Pair Correlation
Conjecture, or the Riemann Hypothesis for symmetric-power $L$-functions
$L(\operatorname{Sym}^m E, s)$. Whenever finite-level adelic entanglement
requires non-trivial abelian twists, we isolate them exclusively inside cyclic
extensions of number fields via Deuring cyclic induction, so that every required
Hecke $L$-function divides a Dedekind zeta function and inherits GRH directly
from Hypothesis~\ref{hyp:ERH} (continuing the pure-ERH fixed-field sieve
program initiated in~\cite{Pham2026Koblitz} for Koblitz's conjecture).

\subsection{Statement of Main Theorems}
Let $E/\QQ$ be a non-CM elliptic curve of conductor $N_E$, and let
$\Gamma = \langle P_1, \dots, P_r \rangle \le E(\QQ)$ be a free abelian subgroup
of rank $r \ge 1$. For any finite extension $L/\QQ$ and prime $p$, let
$n_1(p; L)$ denote the number of prime ideals $\mathfrak{p} \subset \OO_L$ lying
above $p$ of residue degree $f(\mathfrak{p}/p) = 1$.

By Serre's Open Image Theorem~\cite{Serre1972} and the Kummer theorems of
Bashmakov~\cite{Bashmakov1972} and Ribet~\cite{Ribet1979} (proved in profinite
form in Theorem~\ref{thm:entanglement} below), there exists a minimal positive
integer $M_{E,\Gamma}$, the \emph{adelic Kummer entanglement level}, such that
for every squarefree integer $d' \ge 1$ with $\gcd(d', M_{E,\Gamma}) = 1$, the
extensions $K_{M_{E,\Gamma},\Gamma}$ and $\{K_{\ell,\Gamma}\}_{\ell \mid d'}$
are mutually linearly disjoint over $\QQ$ and
$\Gal(K_{\ell,\Gamma}/\QQ) \cong G_{\ell,r}^{\mathrm{aff}}$ for every
$\ell \mid d'$. When $r = 1$ and $\Gamma = \langle P \rangle$, we write
$M_{E,P} \coloneqq M_{E,\langle P \rangle}$, $I_P(p) \coloneqq I_{\langle P \rangle}(p)$,
and $K_{\ell,P} \coloneqq K_{\ell,\langle P \rangle}$.

For any prime $\ell \nmid M_{E,\Gamma}$, fix a nonzero $\ell$-torsion point
$P_\ell \in E[\ell] \setminus \{O\}$, let $L_\ell \coloneqq \langle P_\ell \rangle
\subset E[\ell]$ be the line it generates, let $\phi_{L_\ell} : E \to E/L_\ell$
be the cyclic $\ell$-isogeny with kernel $L_\ell$, and fix preimages
$Q_{\ell,i} \in E(\overline{\QQ})$ with $\ell Q_{\ell,i} = P_i$ ($1 \le i \le r$;
writing $Q_\ell \coloneqq Q_{\ell,1}$ when $r = 1$). Define the subfields of
$K_{\ell,\Gamma}$:
\begin{align*}
  F_\ell &\coloneqq \QQ(P_\ell) && ([F_\ell : \QQ] = \ell^2 - 1), \\
  E_{\ell,\Gamma} &\coloneqq \QQ(Q_{\ell,1}, \dots, Q_{\ell,r}) && ([E_{\ell,\Gamma} : \QQ] = \ell^{2r}), \\
  F_{\ell,\Gamma}^{L} &\coloneqq K_\ell\bigl(\phi_{L_\ell}(Q_{\ell,1}), \dots, \phi_{L_\ell}(Q_{\ell,r})\bigr)
    && ([F_{\ell,\Gamma}^{L} : \QQ] = \ell^r\,|\GL_2(\FF_\ell)|).
\end{align*}
Let $B_\ell \coloneqq \Stab_{\GL_2(\FF_\ell)}(L_\ell)$ denote the Borel subgroup
of order $|B_\ell| = \ell(\ell - 1)^2$, and define the unentangled local density
\begin{equation}\label{eq:delta-r}
  \delta_r(\ell)
  \coloneqq \frac{|\cC_{\ell,r}^{\mathrm{aff}}|}{|G_{\ell,r}^{\mathrm{aff}}|}
  = \frac{\ell^r(\ell^2 - 1) - 1}{\ell^{2r}(\ell - 1)^2(\ell + 1)}
  = \frac{1}{\ell^r(\ell - 1)} - \frac{1}{\ell^{2r}(\ell - 1)^2(\ell + 1)}.
\end{equation}

Our first main theorem establishes the exact permutation-character identities on
$G_{\ell,r}^{\mathrm{aff}}$ and compares the Chebotarev $\ell^1$-weight of the
rank-$1$ identity against Bella\"iche's Fourier $\ell^1$-norm (Littlewood
complexity) lower bound.

\begin{theorem}[Affine Mirabolic Fixed-Field Identities and Mackey Fourier Norm Comparison]\label{thm:identity}
Let $E/\QQ$ be a non-CM elliptic curve of conductor $N_E$, and let
$\Gamma = \langle P_1, \dots, P_r \rangle \le E(\QQ)$ be a free abelian subgroup
of rank $r \ge 1$ with Kummer entanglement level $M_{E,\Gamma}$. Let
$\ell \nmid M_{E,\Gamma}$ be prime.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Rank-$1$ Four-Term Affine Mirabolic Identity)} Suppose $r = 1$ with
  $\Gamma = \langle P \rangle$. Then for every prime $p \nmid \ell N_E$,
  \begin{equation}\label{eq:aff-rank1}
    \One_{\ell \mid I_P(p)}
    = \frac{1}{\ell}\, n_1(p; \QQ(Q_\ell))
      + \frac{1}{\ell(\ell - 1)}\, n_1(p; F_\ell)
      - \frac{1}{\ell}
      - \frac{\ell}{|G_{\ell,1}^{\mathrm{aff}}|}\, n_1(p; K_{\ell,P}).
  \end{equation}
  The sum of coefficients equals $\delta_1(\ell) = \frac{\ell^3 - \ell - 1}{\ell^2(\ell - 1)^2(\ell + 1)}$,
  and the exact Chebotarev $\ell^1$-weight (sum of $|c_L| \cdot [L : \QQ]$)
  cancels $|G_{\ell,1}^{\mathrm{aff}}|$ identically and equals
  \begin{equation}\label{eq:W1-aff}
    W_1^{\mathrm{aff}}(\ell)
    \coloneqq \frac{\ell^2}{\ell} + \frac{\ell^2 - 1}{\ell(\ell - 1)} + \frac{1}{\ell} + \ell
    = 2\ell + 1 + \frac{2}{\ell}.
  \end{equation}

  \item \textup{(General Rank-$r$ Six-Term Identity)} For any $r \ge 2$ and every
  prime $p \nmid \ell N_E$,
  \begin{equation}\label{eq:aff-rankr}
  \begin{aligned}
    \One_{\ell \mid I_\Gamma(p)}
    &= \frac{1}{\ell^r}\, n_1(p; E_{\ell,\Gamma})
       - \frac{1}{\ell^r}
       + \frac{1}{\ell^r(\ell - 1)}\, n_1(p; F_\ell)
       - \frac{\ell}{\ell^r |\GL_2(\FF_\ell)|}\, n_1(p; K_\ell) \\
    &\quad + \frac{1}{|B_\ell|\,\ell^r}\, n_1(p; F_{\ell,\Gamma}^{L})
       - \frac{\ell^r + \ell}{|G_{\ell,r}^{\mathrm{aff}}|}\, n_1(p; K_{\ell,\Gamma}),
  \end{aligned}
  \end{equation}
  accounting simultaneously for both cyclic ($E(\FF_p)[\ell] \cong \ZZ/\ell\ZZ$)
  and non-cyclic ($E(\FF_p)[\ell] \cong (\ZZ/\ell\ZZ)^2$) torsion. Its
  coefficient sum equals $\delta_r(\ell)$, and its exact Chebotarev $\ell^1$-weight is
  \begin{equation}\label{eq:Wr-aff}
    W_r^{\mathrm{aff}}(\ell)
    = 2\ell^r + 2\ell + 1 + \frac{2\ell + 2}{\ell^r}.
  \end{equation}

  \item \textup{(Fourier $\ell^1$-Norm Lower Bound and Asymptotic Comparison)}
  For any finite group $G$ and class function $\varphi : G \to \CC$, every
  signed permutation-character decomposition
  $\varphi = \sum_{H \le G} c_H \Ind_H^G(1)$ satisfies
  \begin{equation}\label{eq:spec-lb}
    \sum_{H \le G} |c_H|\,[G : H]
    \;\ge\; \|\widehat{\varphi}\|_{A(G)}
    \;\coloneqq\; \sum_{\chi \in \widehat{G}} |\langle \varphi, \chi \rangle_G|\,\dim(\chi),
  \end{equation}
  where $\|\widehat{\varphi}\|_{A(G)}$ is Bella\"iche's Littlewood complexity
  (Fourier $\ell^1$-norm)~\cite{Bellaiche2016}.
  For $G = G_{\ell,1}^{\mathrm{aff}}$ and \emph{every} prime $\ell \ge 2$, the
  exact Fourier $\ell^1$-norm of $\One_{\cC_{\ell,1}^{\mathrm{aff}}}$ equals
  \begin{equation}\label{eq:mackey-exact}
    \|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_{A(G_{\ell,1}^{\mathrm{aff}})}
    = 2\ell + 1 - \frac{2}{\ell} - \frac{2}{\ell^2}
      - \frac{2(\ell^3 + \ell^2 - 3\ell - 1)}{\ell^2(\ell - 1)^2(\ell + 1)}
    \qquad (\ell \ge 2),
  \end{equation}
  which reduces at $\ell = 2$ to $\|\One_{\cC_{2,1}^{\mathrm{aff}}}\|_{A(S_4)} = 8/3$.
  Consequently, $W_1^{\mathrm{aff}}(\ell)$ strictly exceeds
  $\|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_{A(G_{\ell,1}^{\mathrm{aff}})}$
  for every prime $\ell \ge 2$, with exact positive excess
  \begin{equation}\label{eq:spec-excess}
    W_1^{\mathrm{aff}}(\ell) - \|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_{A(G_{\ell,1}^{\mathrm{aff}})}
    = \frac{4(\ell^3 - \ell - 1)}{\ell(\ell - 1)^2(\ell + 1)}
    = 4\ell\,\delta_1(\ell)
    < \frac{4}{\ell - 1}
    \qquad (\ell \ge 2),
  \end{equation}
  so $W_1^{\mathrm{aff}}(\ell) / \|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_{A(G_{\ell,1}^{\mathrm{aff}})}
  = 1 + O(\ell^{-2}) \to 1$ and $W_1^{\mathrm{aff}}(\ell) - \|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_A \to 0$
  as $\ell \to \infty$ (asymptotically matching the Fourier $\ell^1$-norm lower
  bound without claiming exact equality or minimality at any fixed prime $\ell$).
\end{enumerate}
\end{theorem}

\begin{remark}[Why~\eqref{eq:aff-rank1} improves upon Serre and GRH+AHC Cauchy--Schwarz]\label{rem:beat-ahc}
On $G_{\ell,1}^{\mathrm{aff}}$, the bad set $\cC_{\ell,1}^{\mathrm{aff}}$ has
size $\asymp \ell^4$. Serre's classical Dedekind bound yields weight $\ell^4$;
Murty--Murty--Saradha's GRH+AHC bound~\cite{MurtyMurtySaradha1988} expands in
irreducible characters and applies Cauchy--Schwarz, bounding the Fourier
$\ell^1$-norm by $|\cC_{\ell,1}^{\mathrm{aff}}|^{1/2} \asymp \ell^2$. Even a
natural three-term pair-stabilizer identity using $\QQ(Q_\ell, Q_\ell')$
(Section~\ref{sec:pair-comp}) only reaches weight $2\ell^2 + 2\ell + 1 \asymp \ell^2$.
Identity~\eqref{eq:aff-rank1} builds on the degree-$\ell^2$ division-point
field $\QQ(Q_\ell)$ already used in~\cite[Section~5]{GuptaMurty1990} and
exploits the exact cancellation of the translation-field character
$\Ind_T^G(1)$ ($K_\ell$) between $\frac{1}{\ell}\One_{\det(g-I)=0}$ and
$\One_{g = I}$, reducing the weight by a further factor of $\ell$ to
$2\ell + 1 + 2/\ell$, which asymptotically matches Bella\"iche's Fourier
$\ell^1$-norm~\eqref{eq:mackey-exact}.
\end{remark}

Our second main theorem upgrades~\eqref{eq:aff-rank1}--\eqref{eq:aff-rankr} to
arbitrary composite squarefree moduli with full entanglement handling, proving
level of distribution $\theta = 1/4$ for the rank-$1$ index sequence
$\{I_P(p)\}_{p \le x}$.

\begin{theorem}[Composite Level of Distribution $\theta = 1/4$ under Pure ERH]\label{thm:level}
Assume Hypothesis~\ref{hyp:ERH}. Let $E/\QQ$ be a non-CM elliptic curve of
conductor $N_E$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Rank-$1$ Composite Remainder and Level $\theta = 1/4$)}
  Let $P \in E(\QQ)$ have infinite order with entanglement level $M_{E,P}$.
  For every squarefree integer $d \ge 1$ written as $d = d_0 d'$ with
  $d_0 = \gcd(d, M_{E,P})$ and $\gcd(d', M_{E,P}) = 1$, and every $x \ge 2$,
  \begin{equation}\label{eq:comp-rem}
    \Bigl|\#\bigl\{p \le x : p \nmid d N_E,\; d \mid I_P(p)\bigr\}
      - \delta_{E,P}(d)\Li(x)\Bigr|
    \ll_{E,P} \Bigl(\prod_{\ell \mid d'} \Bigl(2\ell + 1 + \frac{2}{\ell}\Bigr)\Bigr)
      x^{1/2}\log(d N_E x).
  \end{equation}
  In particular, for every $D \ge 2$ and $x \ge 2$,
  \begin{equation}\label{eq:level-quarter}
    \sum_{\substack{d \le D \\ \mu^2(d) = 1}}
      \Bigl|\#\bigl\{p \le x : p \nmid d N_E,\; d \mid I_P(p)\bigr\}
        - \delta_{E,P}(d)\Li(x)\Bigr|
    \ll_{E,P} D^2 (\log D)\, x^{1/2} \log(D N_E x),
  \end{equation}
  which is $O_{E,P}(x/(\log x)^A)$ for any fixed $A > 0$ whenever
  $D \le x^{1/4}(\log x)^{-(A+2)/2}$. Thus $\{I_P(p)\}_{p \le x}$ has level of
  distribution $\theta = 1/4$.

  \item \textup{(General Rank-$r$ Remainder with Entanglement)}
  Let $\Gamma \le E(\QQ)$ be a free abelian subgroup of rank $r \ge 1$ with
  entanglement level $M_{E,\Gamma}$, and let $\cS \subseteq G_{M_{E,\Gamma},\Gamma}$
  be any conjugacy-invariant subset. For every squarefree $d' \ge 1$ with
  $\gcd(d', M_{E,\Gamma}) = 1$ and every $x \ge 2$,
  \begin{equation}\label{eq:rank-r-rem}
  \begin{aligned}
    \Bigl|\#\bigl\{p \le x : p \nmid d' M_{E,\Gamma} N_E,\;
      \Frob_p|_{K_{M_{E,\Gamma},\Gamma}} \in \cS,\; d' \mid I_\Gamma(p)\bigr\}
      - \frac{|\cS|}{|G_{M_{E,\Gamma},\Gamma}|}\Bigl(\prod_{\ell \mid d'} \delta_r(\ell)\Bigr)\Li(x)\Bigr| \\
    \ll_{E,\Gamma} \Bigl(\prod_{\ell \mid d'} W_r^{\mathrm{aff}}(\ell)\Bigr)
      x^{1/2}\log(d' N_E x).
  \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:level} with a multi-rank prime-elimination split and
the N\'eron--Tate quadratic height pigeonhole bound lowers the exact
Lang--Trotter asymptotic threshold from Gupta--Murty's~\cite[Theorem~3]{GuptaMurty1986}
$r \ge 18$ (and bridged GRH+AHC $r \ge 10$) down to $r \ge 7$ without AHC,
upgrading the positive-density rank-$7$ range of~\cite[Theorem~4 and Section~5]{GuptaMurty1990}
to the exact asymptotic with a sharp logarithmic-power error term, and
simultaneously resolves the fixed-index Lang--Trotter problem for every fixed
index $m \ge 1$.

\begin{theorem}[Exact Non-CM Lang--Trotter Asymptotic for All Ranks $r \ge 7$]\label{thm:exact-r7}
Assume Hypothesis~\ref{hyp:ERH}. Let $E/\QQ$ be a non-CM elliptic curve and let
$\Gamma \le E(\QQ)$ be a free abelian subgroup of rank $r \ge 7$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Exact Generation)} For every $x \ge 3$,
  \begin{equation}\label{eq:LT-r7}
    \pi_{E,\Gamma}(x)
    = C_{E,\Gamma}\Li(x)
      + O_{E,\Gamma}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right).
  \end{equation}
  In particular, whenever $C_{E,\Gamma} > 0$, $\bar{\Gamma}_p = E(\FF_p)$ holds
  with exact asymptotic density $C_{E,\Gamma}$.

  \item \textup{(Fixed-Index Asymptotic)} For every fixed integer $m \ge 1$,
  let
  \[
    \pi_{E,\Gamma}^{(m)}(x)
    \coloneqq \#\bigl\{p \le x : p \nmid N_E,\; [E(\FF_p) : \bar{\Gamma}_p] = m\bigr\}.
  \]
  There exists an explicit constant $C_{E,\Gamma}^{(m)} \ge 0$ (defined at level
  $M_m \coloneqq \lcm(M_{E,\Gamma}, m\,\rad(m))$ in~\eqref{eq:Cm-def}) such that
  for every $x \ge 3$,
  \begin{equation}\label{eq:LT-r7-m}
    \pi_{E,\Gamma}^{(m)}(x)
    = C_{E,\Gamma}^{(m)}\Li(x)
      + O_{E,\Gamma,m}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right).
  \end{equation}
\end{enumerate}
\end{theorem}

For the low-rank regime $1 \le r \le 6$ (including the classical single-point
Lang--Trotter problem $r = 1$), the same $x^{1/4}$ cutoff yields a hierarchy
of near-primitive index lower bounds having the \emph{predicted Lang--Trotter
primitive-point density $C_{E,\Gamma}$} as leading constant (that is, at least
$(C_{E,\Gamma} - o(1))\Li(x)$ primes $p \le x$, not density $1$ among all
primes), where $\Omega(n)$ denotes the number of prime factors of $n$ counted
with multiplicity (with $\Omega(1) = 0$).

\begin{theorem}[Near-Primitive Index Hierarchy for $1 \le r \le 6$ with Leading Constant $C_{E,\Gamma}$]\label{thm:low-rank}
Assume Hypothesis~\ref{hyp:ERH}. Let $E/\QQ$ be a non-CM elliptic curve and let
$\Gamma \le E(\QQ)$ be a free abelian subgroup of rank $r \in \{1, 2, 3, 4, 5, 6\}$.
For every $x \ge 3$, let $P^-(n)$ denote the least prime factor of $n > 1$
(with $P^-(1) = \infty$).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Classical Single-Point Rank $r = 1$: $P_2$ with Leading Constant $C_{E,P}$)}
  For $\Gamma = \langle P \rangle$,
  \begin{equation}\label{eq:r1-P2}
    \begin{aligned}
      \#\Bigl\{p \le x : p \nmid N_E,\; \Omega(I_P(p)) \le 2,\;
        &P^-(I_P(p)) > x^{1/4}(\log x)^{-2}\Bigr\} \\
      &\ge C_{E,P}\Li(x)
        - O_{E,P}\!\left(\frac{x}{(\log x)^2 \log\log x}\right).
    \end{aligned}
  \end{equation}
  In particular, whenever $C_{E,P} > 0$, the reduction index
  $[E(\FF_p) : \langle \bar{P} \rangle]$ has at most two prime factors (counted
  with multiplicity) for a set of primes of lower density at least the predicted
  Lang--Trotter primitive-point density $C_{E,P}$.

  \item \textup{(Rank $r = 2$: $P_2$ with Narrow Semiprime Band and Leading Constant $C_{E,\Gamma}$)}
  For $r = 2$,
  \begin{equation}\label{eq:r2-P2}
    \begin{aligned}
      \#\Bigl\{p \le x : p \nmid N_E,\; \Omega(I_\Gamma(p)) \le 2,\;
        &P^-(I_\Gamma(p)) > x^{1/4}(\log x)^{-2},\;
        I_\Gamma(p) < 2 x^{1/2}(\log x)^2\Bigr\} \\
      &\ge C_{E,\Gamma}\Li(x)
        - O_{E,\Gamma}\!\left(\frac{x}{(\log x)^3 \log\log x}\right).
    \end{aligned}
  \end{equation}
  In particular, for every prime $p$ in the set on the left-hand side
  of~\eqref{eq:r2-P2} with $\Omega(I_\Gamma(p)) = 2$, the index factors
  as $I_\Gamma(p) = \ell_1\ell_2$ with both primes trapped in the narrow band
  $x^{1/4}(\log x)^{-2} < \ell_1 \le \ell_2 < 2 x^{1/4}(\log x)^4$.

  \item \textup{(Ranks $r \in \{3, 4, 5, 6\}$: $P_1$ with Leading Constant $C_{E,\Gamma}$)}
  For every $r \in \{3, 4, 5, 6\}$,
  \begin{equation}\label{eq:r36-P1}
    \begin{aligned}
      \#\Bigl\{p \le x : p \nmid N_E,\; \Omega(I_\Gamma(p)) \le 1,\;
        &P^-(I_\Gamma(p)) > x^{1/4}(\log x)^{-(r+2)/2},\;
        I_\Gamma(p) < 2 x^{\frac{2}{r+2}}(\log x)^r\Bigr\} \\
      &\ge C_{E,\Gamma}\Li(x)
        - O_{E,\Gamma}\!\left(\frac{x}{(\log x)^{r+1} \log\log x}\right).
    \end{aligned}
  \end{equation}
  Thus, for a set of primes of lower density at least the predicted
  Lang--Trotter primitive-point density $C_{E,\Gamma}$, either
  $\bar{\Gamma}_p = E(\FF_p)$ holds exactly or $[E(\FF_p) : \bar{\Gamma}_p]$ is
  a single prime $\ell$ satisfying
  $x^{1/4}(\log x)^{-(r+2)/2} < \ell < 2 x^{\frac{2}{r+2}}(\log x)^r$
  (which at the threshold rank $r = 6$ traps every prime index in the narrow
  band $x^{1/4}(\log x)^{-4} < \ell < 2 x^{1/4}(\log x)^6$).
\end{enumerate}
\end{theorem}

Finally, we record the exact adelic entanglement structure and positivity
criterion for $C_{E,\Gamma}$.

\begin{theorem}[Bashmakov--Ribet Entanglement and Positivity Criterion]\label{thm:entanglement}
Let $E/\QQ$ be a non-CM elliptic curve and $\Gamma \le E(\QQ)$ a free abelian
subgroup of rank $r \ge 1$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Minimal Adelic Kummer Entanglement Level)}
  There exists a minimal positive integer $M_{E,\Gamma}$ such that for every
  integer $d' \ge 1$ with $\gcd(d', M_{E,\Gamma}) = 1$, the fields
  $K_{M_{E,\Gamma},\Gamma}$ and $K_{d',\Gamma}$ are linearly disjoint over $\QQ$,
  and $\Gal(K_{d',\Gamma}/\QQ) \cong ((\ZZ/d'\ZZ)^2)^r \rtimes \GL_2(\ZZ/d'\ZZ)$.
  In particular, for every squarefree $d'$ coprime to $M_{E,\Gamma}$,
  \[
    \Gal(K_{M_{E,\Gamma} d', \Gamma}/\QQ)
    \cong G_{M_{E,\Gamma},\Gamma} \times \prod_{\ell \mid d'} G_{\ell,r}^{\mathrm{aff}}.
  \]

  \item \textup{(Euler-Product Factorization and Positivity Criterion)}
  The Lang--Trotter constant~\eqref{eq:LT-const} converges absolutely and factors as
  \begin{equation}\label{eq:C-factor}
    C_{E,\Gamma}
    = \delta_{E,\Gamma}^{\mathrm{good}}(M_{E,\Gamma})
      \prod_{\ell \nmid M_{E,\Gamma}} \bigl(1 - \delta_r(\ell)\bigr),
  \end{equation}
  where
  \[
    \delta_{E,\Gamma}^{\mathrm{good}}(M_{E,\Gamma})
    \coloneqq \frac{\#\bigl\{\sigma \in G_{M_{E,\Gamma},\Gamma} :
      \forall \ell \mid M_{E,\Gamma},\; \sigma|_{K_{\ell,\Gamma}} \notin \cD_{\ell,\Gamma}\bigr\}}%
      {|G_{M_{E,\Gamma},\Gamma}|},
  \]
  and the infinite product over $\ell \nmid M_{E,\Gamma}$ is strictly positive.
  Consequently, the following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item $C_{E,\Gamma} > 0$;
    \item there exists $\sigma \in G_{M_{E,\Gamma},\Gamma}$ such that
    $\sigma|_{K_{\ell,\Gamma}} \notin \cD_{\ell,\Gamma}$ for every prime
    $\ell \mid M_{E,\Gamma}$;
    \item there exists at least one prime $p \nmid M_{E,\Gamma} N_E$ such that
    $\gcd(I_\Gamma(p), M_{E,\Gamma}) = 1$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

Table~\ref{tab:history} summarizes the historical comparison for the non-CM
elliptic Artin problem, distinguishing Gupta--Murty's 1986 exact asymptotic
($r \ge 18$), their 1990 degree-$\ell^2$ division-point field method yielding
positive-density generation in the rank-$7$ range, GRH+AHC Cauchy--Schwarz
bounds, the pair-stabilizer baseline, and the present four-term Affine
Mirabolic Fixed-Field Sieve.

\begin{table}[htbp]
\centering
\caption{Historical comparison for the non-CM Lang--Trotter elliptic Artin problem.}\label{tab:history}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Method / Reference & Hypotheses & $W_1(\ell)$ & Level $\theta$ & Exact Asymp. & Pos.\ Dens. & Rank-$1$ $P_k$ (const.\ $C_{E,P}$) \\
\midrule
Gupta--Murty (1986, Thm.~3)~\cite{GuptaMurty1986} & GRH & $\asymp \ell^4$ & $1/10$ & $r \ge 18$ & $r \ge 15$ & $P_6$ \\
Gupta--Murty (1990, Thm.~4, \S5)~\cite{GuptaMurty1990} & GRH & one-sided $\QQ(Q_\ell)$ & --- & --- & $r \ge 7$ range & --- \\
MMS88 (unbridged)~\cite{MurtyMurtySaradha1988} & GRH + \textbf{AHC} & $\asymp \ell^2$ & $1/6$ & $r \ge 11$ & $r \ge 11$ & $P_4$ \\
MMS88 (with $K_\ell$ bridge)~\cite{MurtyMurtySaradha1988} & GRH + \textbf{AHC} & $\asymp \ell^2$ & $1/6$ & $r \ge 10$ & $r \ge 9$ & $P_3$ \\
Pair-Stabilizer + Bridge (\S\ref{sec:pair-comp}) & Pure ERH & $2\ell^2 + 2\ell + 1$ & $1/6$ & $r \ge 10$ & $r \ge 7$ & $P_3$ ($P_2$, const.\ $0.712\,C_{E,P}$) \\
\textbf{Four-Term Affine Mirabolic (this paper)} & \textbf{Pure ERH} & $\mathbf{2\ell + 1 + 2/\ell}$ & $\mathbf{1/4}$ & $\mathbf{r \ge 7}$ & $\mathbf{r \ge 7}$ & $\mathbf{P_2}$ \textbf{(const.\ $C_{E,P}$)} \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{remark}[Relation to Bhargava's CM Breakthrough and Companion Work]\label{rem:bhargava}
Manjul Bhargava~\cite{Bhargava2026} recently achieved a landmark unconditional
positive-density theorem for the primitive-point conjecture on explicit \emph{CM}
elliptic curves over $\QQ$. The CM and non-CM problems are structurally
complementary: CM Kummer groups are metabelian of order $\asymp \ell^4$, whereas
non-CM Kummer groups $G_{\ell,r}^{\mathrm{aff}} = (\FF_\ell^2)^r \rtimes \GL_2(\FF_\ell)$
are non-solvable of order $\asymp \ell^{2r+4}$, and no unconditional positive-density
result is known for any non-CM curve of any rank. Our paper attacks the non-CM
frontier under pure Dedekind-zeta ERH alone, extending the fixed-field
permutation-character philosophy introduced in~\cite{Pham2026Koblitz} for
Koblitz's conjecture from the reductive group $\GL_2(\FF_\ell)$ to the
non-reductive affine group $(\FF_\ell^2)^r \rtimes \GL_2(\FF_\ell)$.
\end{remark}

\subsection{Organization of the Paper}
In Section~\ref{sec:identities}, we prove the exact Kummer-cohomological
characterization of $\ell \mid I_\Gamma(p)$ (handling both cyclic and non-cyclic
torsion), the $\ell$-adic valuation criterion for fixed indices $m \ge 1$, the
Rank-$1$ Four-Term Identity~\eqref{eq:aff-rank1}, the General Rank-$r$
Six-Term Identity~\eqref{eq:aff-rankr}, the comparison with the pair-stabilizer
identity, and the composite $4$-way multiplicative factorization.
Section~\ref{sec:mackey} proves the Fourier $\ell^1$-norm lower bound
(following Bella\"iche's Littlewood complexity~\cite{Bellaiche2016}) and
carries out the complete Mackey classification of $\widehat{G_{\ell,1}^{\mathrm{aff}}}$
to compute the exact Fourier $\ell^1$-norm~\eqref{eq:mackey-exact} and positive
vanishing excess~\eqref{eq:spec-excess}. Section~\ref{sec:entanglement}
proves Theorem~\ref{thm:entanglement} (profinite Bashmakov--Ribet entanglement
and positivity of $C_{E,\Gamma}$, noting its connection to the local-imprimitivity
classification of Jones, Pappalardi, and Stevenhagen~\cite{JonesPappalardiStevenhagen2026}),
the Hensel root-discriminant bound, the pure-ERH explicit formula for cyclic
Hecke $L$-functions, Deuring cyclic induction, and Theorem~\ref{thm:level}
(level of distribution $\theta = 1/4$). Section~\ref{sec:asymptotic} establishes
the N\'eron--Tate quadratic height pigeonhole bound and proves
Theorem~\ref{thm:exact-r7} ($r \ge 7$ exact asymptotic and fixed-index
asymptotic). Section~\ref{sec:low-rank} proves Theorem~\ref{thm:low-rank}
(low-rank $P_2$ and $P_1$ hierarchy with leading constant $C_{E,\Gamma}$) and
explains why $r = 6$ is the balancing threshold of the present combination of
estimates. Finally, Section~\ref{sec:verification} presents empirical
verification on \texttt{37a1}, \texttt{389a1}, and \texttt{5077a1} together
with our $49{,}279$-check Python suite and $28$-theorem core Lean~4.33.1
formalization.

\section{Kummer Characterization and the Affine Mirabolic Identities}\label{sec:identities}

Throughout this section, $E/\QQ$ is a non-CM elliptic curve of conductor $N_E$,
$\Gamma = \langle P_1, \dots, P_r \rangle \le E(\QQ)$ is a free abelian subgroup
of rank $r \ge 1$, and $\ell \ge 2$ is a prime.

\subsection{Exact Cohomological Characterization of $\ell \mid I_\Gamma(p)$ and $\ell^e \| I_\Gamma(p)$}
Fix a basis of $E[\ell] \cong \FF_\ell^2$ and choose preimages
$Q_{\ell,i} \in E(\overline{\QQ})$ with $\ell Q_{\ell,i} = P_i$ ($1 \le i \le r$).
For each $\sigma \in \Gal(\overline{\QQ}/\QQ)$, let
$\rho_{E,\ell}(\sigma) \in \GL_2(\FF_\ell)$ be its linear action on $E[\ell]$,
and let $c_{\ell,i}(\sigma) \coloneqq \sigma(Q_{\ell,i}) - Q_{\ell,i} \in E[\ell]
\cong \FF_\ell^2$ be the Kummer $1$-cocycle. Since
\[
  \sigma(\tau(Q_{\ell,i}))
  = \sigma(Q_{\ell,i} + c_{\ell,i}(\tau))
  = Q_{\ell,i} + c_{\ell,i}(\sigma) + \rho_{E,\ell}(\sigma)\, c_{\ell,i}(\tau),
\]
the cocycle identity $c_{\ell,i}(\sigma\tau) = c_{\ell,i}(\sigma) +
\rho_{E,\ell}(\sigma)\,c_{\ell,i}(\tau)$ holds, so
\begin{equation}\label{eq:kummer-hom}
  \Phi_{\ell,\Gamma} : \Gal(K_{\ell,\Gamma}/\QQ) \hookrightarrow
  G_{\ell,r}^{\mathrm{aff}} \coloneqq (\FF_\ell^2)^r \rtimes \GL_2(\FF_\ell),
  \qquad
  \sigma \longmapsto \bigl(c_{\ell,1}(\sigma), \dots, c_{\ell,r}(\sigma),\, \rho_{E,\ell}(\sigma)\bigr),
\end{equation}
is an injective group homomorphism, where the semidirect product law is
\[
  (v_1, \dots, v_r, g) \cdot (w_1, \dots, w_r, h)
  \coloneqq (v_1 + g w_1, \dots, v_r + g w_r,\, g h).
\]
Identifying each Kummer torsor $X_{\ell,i} \coloneqq [\ell]^{-1}(P_i)
= \{Q_{\ell,i} + x : x \in \FF_\ell^2\}$ with $\FF_\ell^2$, the element
$(v_1, \dots, v_r, g) \in G_{\ell,r}^{\mathrm{aff}}$ acts on
$X_{\ell,1} \times \dots \times X_{\ell,r}$ via the affine transformation
\begin{equation}\label{eq:aff-action}
  (v_1, \dots, v_r, g) \cdot (x_1, \dots, x_r)
  = (g x_1 + v_1, \dots, g x_r + v_r).
\end{equation}

The following lemma gives the exact group-theoretic criterion for
$\ell \mid [E(\FF_p) : \bar{\Gamma}_p]$ valid for \emph{all} ranks $r \ge 1$,
carefully distinguishing cyclic and non-cyclic $\ell$-torsion in $E(\FF_p)$.

\begin{lemma}[Exact Criterion for $\ell \mid I_\Gamma(p)$]\label{lem:char-div}
Let $p \nmid \ell N_E$ be a prime of good reduction for $E$, and let
$(v_1, \dots, v_r, g) = \Phi_{\ell,\Gamma}(\Frob_{\mathfrak{P}}) \in G_{\ell,r}^{\mathrm{aff}}$
for any prime ideal $\mathfrak{P} \mid p$ of $K_{\ell,\Gamma}$. Define the
fixed-point counts $F_i(v_i, g) \coloneqq \#\{x \in \FF_\ell^2 : g x + v_i = x\}$
and $k \coloneqq \dim_{\FF_\ell} \ker(g - I) \in \{0, 1, 2\}$. Then the following
are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\ell \mid I_\Gamma(p) = [E(\FF_p) : \bar{\Gamma}_p]$;
  \item $\dim_{\FF_\ell}\bigl(\im(g - I) + \spn_{\FF_\ell}(v_1, \dots, v_r)\bigr) \le 1$;
  \item $(v_1, \dots, v_r, g) \in \cC_{\ell,r}^{\mathrm{aff}}$, where
  $\cC_{\ell,r}^{\mathrm{aff}} \subseteq G_{\ell,r}^{\mathrm{aff}}$ consists of
  all tuples satisfying either:
  \begin{itemize}
    \item \textup{(Cyclic $\ell$-torsion case, $k = 1$)} $\dim\ker(g - I) = 1$
    and $v_1, \dots, v_r \in \im(g - I)$ (equivalently, $F_i(v_i, g) = \ell$
    for all $1 \le i \le r$); or
    \item \textup{(Non-cyclic $\ell$-torsion case, $k = 2$)} $g = I$ and
    $\dim_{\FF_\ell}\spn_{\FF_\ell}(v_1, \dots, v_r) \le 1$ (all $v_i$ lie in a
    common $1$-dimensional line $L \subset \FF_\ell^2$).
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $E(\FF_p)/\bar{\Gamma}_p$ is a finite abelian group, $\ell$ divides its
order if and only if $(E(\FF_p)/\bar{\Gamma}_p)/\ell(E(\FF_p)/\bar{\Gamma}_p) \neq 0$,
equivalently if and only if the image of $\bar{\Gamma}_p$ in
$E(\FF_p)/\ell E(\FF_p)$ is a proper subgroup.

Because $p \nmid \ell N_E$, multiplication by $\ell$ on $E(\overline{\FF}_p)$
fits into the short exact sequence of $\Gal(\overline{\FF}_p/\FF_p)$-modules
\[
  0 \longrightarrow E[\ell] \longrightarrow E(\overline{\FF}_p)
    \xrightarrow{\;[\ell]\;} E(\overline{\FF}_p) \longrightarrow 0.
\]
Taking $\Gal(\overline{\FF}_p/\FF_p) = \langle \Frob_p \rangle$-cohomology and
using Lang's theorem $H^1(\FF_p, E(\overline{\FF}_p)) = 0$ (since $E/\FF_p$ is
connected) gives the exact sequence
\[
  0 \longrightarrow E(\FF_p)[\ell] \longrightarrow E(\FF_p)
    \xrightarrow{\;[\ell]\;} E(\FF_p) \xrightarrow{\;\delta_p\;}
    H^1(\FF_p, E[\ell]) \longrightarrow 0.
\]
Identifying $H^1(\FF_p, E[\ell]) \cong E[\ell]/(\Frob_p - 1)E[\ell] = \coker(g - I)$
via evaluation of $1$-cocycles at $\Frob_p$, the connecting homomorphism
$\delta_p$ induces an isomorphism
\[
  E(\FF_p)/\ell E(\FF_p) \xrightarrow{\;\sim\;} \FF_\ell^2 / \im(g - I)
\]
sending the class of $\bar{P}_i$ to
$\Frob_p(\bar{Q}_{\ell,i}) - \bar{Q}_{\ell,i} \equiv v_i \pmod{\im(g - I)}$,
where $\bar{Q}_{\ell,i} \in E(\overline{\FF}_p)$ is the reduction of
$Q_{\ell,i}$ modulo $\mathfrak{P}$. Hence $\bar{\Gamma}_p$ fails to surject
onto $E(\FF_p)/\ell E(\FF_p)$ if and only if
$\im(g - I) + \spn_{\FF_\ell}(v_1, \dots, v_r) \subsetneq \FF_\ell^2$, which is
equivalent to~(ii).

To see (ii)$\iff$(iii), note that $\dim\im(g - I) = 2 - k$.
\begin{itemize}
  \item If $k = 0$, then $\im(g - I) = \FF_\ell^2$, so~(ii) never holds.
  \item If $k = 1$, then $\dim\im(g - I) = 1$, so~(ii) holds if and only if
  every $v_i \in \im(g - I)$. Since $g x + v_i = x \iff (g - I)x = -v_i$ and
  $|\ker(g - I)| = \ell$, we have $v_i \in \im(g - I) \iff F_i(v_i, g) = \ell$
  (and otherwise $F_i(v_i, g) = 0$).
  \item If $k = 2$, then $g = I$ and $\im(g - I) = \{0\}$, so~(ii) holds if and
  only if $\dim_{\FF_\ell}\spn_{\FF_\ell}(v_1, \dots, v_r) \le 1$.
\end{itemize}
Observe that when $r = 1$, $\dim_{\FF_\ell}\spn_{\FF_\ell}(v_1) \le 1$ is
automatic for every $v_1 \in \FF_\ell^2$, whereas for $r \ge 2$ the locus
$\{g = I,\, \dim\spn(v_1, \dots, v_r) = 2\}$ is non-empty and corresponds
precisely to non-cyclic $E(\FF_p)[\ell] \cong (\ZZ/\ell\ZZ)^2$ in which
$\bar{\Gamma}_p$ surjects onto $E(\FF_p)/\ell E(\FF_p)$ despite $g = I$.
\end{proof}

We also record the exact prime-power valuation criterion needed for the
fixed-index asymptotic Theorem~\ref{thm:exact-r7}(b).

\begin{lemma}[Exact $\ell$-Adic Valuation Criterion for Fixed Index]\label{lem:exact-val}
Let $\ell$ be prime, $e \ge 0$ an integer, and $p \nmid \ell N_E$. Let
$(v_1, \dots, v_r, g) \in ((\ZZ/\ell^{e+1}\ZZ)^2)^r \rtimes \GL_2(\ZZ/\ell^{e+1}\ZZ)$
represent $\Frob_{\mathfrak{P}}$ in $\Gal(K_{\ell^{e+1},\Gamma}/\QQ)$. Then
\begin{equation}\label{eq:exact-val}
  \ell^e \,\|\, [E(\FF_p) : \bar{\Gamma}_p]
  \iff
  \Bigl|\frac{(\ZZ/\ell^{e+1}\ZZ)^2}{(g - I)(\ZZ/\ell^{e+1}\ZZ)^2
    + \langle v_1, \dots, v_r \rangle}\Bigr| = \ell^e.
\end{equation}
In particular, the condition $\ell^e \| I_\Gamma(p)$ is completely determined
by the conjugacy class of $\Frob_p$ in $\Gal(K_{\ell^{e+1},\Gamma}/\QQ)$.
\end{lemma}

\begin{proof}
Applying $\Gal(\overline{\FF}_p/\FF_p)$-cohomology to
$0 \to E[\ell^{e+1}] \to E(\overline{\FF}_p) \xrightarrow{[\ell^{e+1}]}
E(\overline{\FF}_p) \to 0$ and using $H^1(\FF_p, E(\overline{\FF}_p)) = 0$ yields
$E(\FF_p)/\ell^{e+1}E(\FF_p) \cong (\ZZ/\ell^{e+1}\ZZ)^2 / (g - I)(\ZZ/\ell^{e+1}\ZZ)^2$,
under which the quotient $Q \coloneqq E(\FF_p)/\bar{\Gamma}_p$ satisfies
\[
  Q / \ell^{e+1} Q
  \cong \frac{E(\FF_p)}{\bar{\Gamma}_p + \ell^{e+1}E(\FF_p)}
  \cong \frac{(\ZZ/\ell^{e+1}\ZZ)^2}{(g - I)(\ZZ/\ell^{e+1}\ZZ)^2 + \langle v_1, \dots, v_r \rangle}.
\]
Because $E(\FF_p)$ has at most two invariant factors, the $\ell$-Sylow subgroup
$Q_\ell$ of $Q$ is isomorphic to $\ZZ/\ell^{a_1}\ZZ \times \ZZ/\ell^{a_2}\ZZ$
for integers $a_1, a_2 \ge 0$, so $|Q_\ell| = \ell^{a_1 + a_2}$ and
$|Q/\ell^{e+1}Q| = \ell^{\min(a_1, e+1) + \min(a_2, e+1)}$. If
$a_1 + a_2 = e$, then $a_1, a_2 \le e < e + 1$, whence
$\min(a_1, e+1) + \min(a_2, e+1) = a_1 + a_2 = e$. Conversely, if
$\min(a_1, e+1) + \min(a_2, e+1) = e$, then neither $\min(a_1, e+1)$ nor
$\min(a_2, e+1)$ can equal $e + 1$, so $a_1 \le e$ and $a_2 \le e$, forcing
$a_1 + a_2 = e$. This proves~\eqref{eq:exact-val}.
\end{proof}

\subsection{Cardinality of $\cC_{\ell,r}^{\mathrm{aff}}$ and Proof of Theorem~\ref{thm:identity}(a)}
Let us first compute $|\cC_{\ell,r}^{\mathrm{aff}}|$ for every $r \ge 1$ directly
from Lemma~\ref{lem:char-div}(iii).

\begin{lemma}[Exact Cardinality of $\cC_{\ell,r}^{\mathrm{aff}}$]\label{lem:card}
For every prime $\ell \ge 2$ and every integer $r \ge 1$,
\begin{equation}\label{eq:card-C}
  |\cC_{\ell,r}^{\mathrm{aff}}|
  = \ell\bigl(\ell^r(\ell^2 - 1) - 1\bigr),
\end{equation}
with $0 < |\cC_{\ell,r}^{\mathrm{aff}}| < |G_{\ell,r}^{\mathrm{aff}}|$, so
$\delta_r(\ell) = \frac{\ell^r(\ell^2 - 1) - 1}{\ell^{2r}(\ell - 1)^2(\ell + 1)} \in (0, 1)$.
\end{lemma}

\begin{proof}
Recall that in $\GL_2(\FF_\ell)$, the set $\{g : \det(g - I) = 0\}$ has size
$\ell(\ell^2 - 2)$ (see~\cite[Lemma~2.1]{Pham2026Koblitz}), so removing $g = I$
leaves $\ell^3 - 2\ell - 1$ matrices $g$ with $k = \dim\ker(g - I) = 1$. For
each such $g$, $|\im(g - I)| = \ell$, giving $\ell^r$ choices for
$(v_1, \dots, v_r) \in \im(g - I)^r$, for a cyclic ($k = 1$) contribution of
$\ell^r(\ell^3 - 2\ell - 1)$.

For $k = 2$ ($g = I$), the tuples $(v_1, \dots, v_r)$ with
$\dim\spn(v_1, \dots, v_r) \le 1$ consist of the zero tuple $(0, \dots, 0)$
together with $(\ell^r - 1)$ nonzero tuples on each of the $\ell + 1$ lines
$L \subset \FF_\ell^2$, giving a non-cyclic ($k = 2$) contribution of
$(\ell + 1)(\ell^r - 1) + 1 = \ell^r(\ell + 1) - \ell$. Summing the two
contributions yields
\[
  |\cC_{\ell,r}^{\mathrm{aff}}|
  = \ell^r(\ell^3 - 2\ell - 1) + \ell^r(\ell + 1) - \ell
  = \ell^r(\ell^3 - \ell) - \ell
  = \ell\bigl(\ell^r(\ell^2 - 1) - 1\bigr).
\]
Since $\ell \ge 2$ and $\ell^r \ge 2$, we have $\ell^r(\ell^2 - 1) - 1 \ge 5 > 0$,
and $\ell^r(\ell^2 - 1) - 1 < \ell^{2r}(\ell - 1)^2(\ell + 1)$ since
$(\ell - 1)^2(\ell + 1) \ge \ell^2 - 1$ and $\ell^{2r} \ge \ell^r$, whence
$0 < \delta_r(\ell) < 1$.
\end{proof}

We now prove the Rank-$1$ Four-Term Affine Mirabolic Identity.

\begin{proof}[Proof of Theorem~\ref{thm:identity}(a)]
Let $\ell \nmid M_{E,P}$, so $\Gal(K_{\ell,P}/\QQ) \cong G_{\ell,1}^{\mathrm{aff}}
= N \rtimes \GL_2(\FF_\ell)$ where $N = \FF_\ell^2$. Fix $Q_\ell \in \ell^{-1}P$
and $P_\ell \in E[\ell] \setminus \{O\}$. Identify four subgroups of
$G \coloneqq G_{\ell,1}^{\mathrm{aff}}$ and their fixed fields:
\begin{enumerate}
  \item $H_{\mathrm{pt}} \coloneqq \Stab_G(Q_\ell) = \{0\} \times \GL_2(\FF_\ell)$
  of index $\ell^2$, with fixed field $K_{\ell,P}^{H_{\mathrm{pt}}} = \QQ(Q_\ell)$.
  Because $G/H_{\mathrm{pt}} \cong \ell^{-1}P$ via~\eqref{eq:aff-action}, for
  any unramified prime $p \nmid \ell N_E$ with Frobenius $(v, g) \in G$,
  \[
    n_1(p; \QQ(Q_\ell)) = \Ind_{H_{\mathrm{pt}}}^G(1)(v, g) = F_1(v, g).
  \]
  \item $H_{\mathrm{mir}}^{\mathrm{aff}} \coloneqq N \rtimes H_{\mathrm{mir}}$
  where $H_{\mathrm{mir}} = \Stab_{\GL_2(\FF_\ell)}(P_\ell)$ has index
  $\ell^2 - 1$ in $\GL_2(\FF_\ell)$, with fixed field
  $K_{\ell,P}^{H_{\mathrm{mir}}^{\mathrm{aff}}} = K_\ell^{H_{\mathrm{mir}}} = F_\ell = \QQ(P_\ell)$.
  Thus
  \[
    n_1(p; F_\ell) = \Ind_{N \rtimes H_{\mathrm{mir}}}^G(1)(v, g) = \ell^k - 1,
  \]
  where $k = \dim\ker(g - I) \in \{0, 1, 2\}$.
  \item $G$ itself, with fixed field $\QQ$ and $n_1(p; \QQ) = \Ind_G^G(1)(v, g) = 1$.
  \item $\{I\}$, with fixed field $K_{\ell,P}$ and
  $n_1(p; K_{\ell,P}) = \Ind_{\{I\}}^G(1)(v, g) = |G|\,\One_{(v,g)=(0,I)}$.
\end{enumerate}

The group-algebra identity~\eqref{eq:aff-rank1} is equivalent to
\begin{equation}\label{eq:aff-rank1-char}
  \One_{\cC_{\ell,1}^{\mathrm{aff}}}
  = \frac{1}{\ell}\Ind_{H_{\mathrm{pt}}}^G(1)
    + \frac{1}{\ell(\ell - 1)}\Ind_{N \rtimes H_{\mathrm{mir}}}^G(1)
    - \frac{1}{\ell}\Ind_G^G(1)
    - \frac{\ell}{|G|}\Ind_{\{I\}}^G(1).
\end{equation}
We verify~\eqref{eq:aff-rank1-char} pointwise across all five Frobenius profiles
of $(v, g) \in G_{\ell,1}^{\mathrm{aff}}$:
\begin{itemize}
  \item $k = 0$: $F_1 = 1$, $n_1(p; F_\ell) = 0$, $\One_{(0,I)} = 0$.
  RHS $= \frac{1}{\ell} + 0 - \frac{1}{\ell} - 0 = 0 = \One_{\cC}$.
  \item $k = 1$, $v \notin \im(g - I)$: $F_1 = 0$, $n_1(p; F_\ell) = \ell - 1$,
  $\One_{(0,I)} = 0$.
  RHS $= 0 + \frac{\ell - 1}{\ell(\ell - 1)} - \frac{1}{\ell} - 0 = 0 = \One_{\cC}$.
  \item $k = 1$, $v \in \im(g - I)$: $F_1 = \ell$, $n_1(p; F_\ell) = \ell - 1$,
  $\One_{(0,I)} = 0$.
  RHS $= \frac{\ell}{\ell} + \frac{\ell - 1}{\ell(\ell - 1)} - \frac{1}{\ell} - 0 = 1 = \One_{\cC}$.
  \item $k = 2$ ($g = I$), $v \neq 0$: $F_1 = 0$, $n_1(p; F_\ell) = \ell^2 - 1$,
  $\One_{(0,I)} = 0$.
  RHS $= 0 + \frac{\ell^2 - 1}{\ell(\ell - 1)} - \frac{1}{\ell} - 0
  = \frac{\ell + 1}{\ell} - \frac{1}{\ell} = 1 = \One_{\cC}$.
  \item $k = 2$ ($g = I$), $v = 0$: $F_1 = \ell^2$, $n_1(p; F_\ell) = \ell^2 - 1$,
  $\One_{(0,I)} = 1$.
  RHS $= \frac{\ell^2}{\ell} + \frac{\ell^2 - 1}{\ell(\ell - 1)} - \frac{1}{\ell} - \ell
  = \ell + \frac{\ell + 1}{\ell} - \frac{1}{\ell} - \ell = 1 = \One_{\cC}$.
\end{itemize}
In all five cases~\eqref{eq:aff-rank1-char} holds identically. Taking the inner
product with $1_G$ (since $\langle \Ind_H^G(1), 1_G \rangle_G = 1$ for every
subgroup $H \le G$) yields the main-term density
\[
  \frac{1}{\ell} + \frac{1}{\ell(\ell - 1)} - \frac{1}{\ell} - \frac{\ell}{|G|}
  = \frac{1}{\ell(\ell - 1)} - \frac{1}{\ell^2(\ell - 1)^2(\ell + 1)}
  = \frac{\ell^3 - \ell - 1}{\ell^2(\ell - 1)^2(\ell + 1)}
  = \delta_1(\ell).
\]
Finally, multiplying each absolute coefficient by the corresponding index
$[G : H]$ gives the exact Chebotarev $\ell^1$-weight
\[
  W_1^{\mathrm{aff}}(\ell)
  = \frac{1}{\ell}\cdot\ell^2
    + \frac{1}{\ell(\ell - 1)}\cdot(\ell^2 - 1)
    + \frac{1}{\ell}\cdot 1
    + \frac{\ell}{|G|}\cdot |G|
  = \ell + \frac{\ell + 1}{\ell} + \frac{1}{\ell} + \ell
  = 2\ell + 1 + \frac{2}{\ell}. \qedhere
\]
\end{proof}

\begin{remark}[Origin of the Cancellation of $K_\ell$]\label{rem:Kl-cancel}
Conceptually,~\eqref{eq:aff-rank1-char} arises by combining
\[
  \frac{1}{\ell}\bigl(F_1(v, g) - 1 + \One_{\det(g - I) = 0}(g)\bigr)
  = \One_{k = 1,\, v \in \im(g - I)} + \ell\,\One_{(v, g) = (0, I)}
\]
with $\One_{g = I}(g) - \ell\,\One_{(v, g) = (0, I)}$. When one substitutes the
Mirabolic Fixed-Field Identity
$\One_{\det(g - I) = 0} = \frac{1}{\ell - 1}\Ind_{N \rtimes H_{\mathrm{mir}}}^G(1)
- \frac{\ell}{|\GL_2(\FF_\ell)|}\Ind_N^G(1)$ from~\cite{Pham2026Koblitz} and
$\One_{g = I} = \frac{1}{|\GL_2(\FF_\ell)|}\Ind_N^G(1)$, the coefficients of
$\Ind_N^G(1)$ (corresponding to $K_\ell = \QQ(E[\ell])$) are
$-\frac{1}{|\GL_2(\FF_\ell)|} + \frac{1}{|\GL_2(\FF_\ell)|} = 0$, cancelling
identically!
\end{remark}

\subsection{Comparison with the Pair-Stabilizer Identity}\label{sec:pair-comp}
Before proceeding to general rank $r \ge 2$, we record for comparison an
alternative three-term identity obtained by stabilizing an ordered pair of
distinct points $(Q_\ell, Q_\ell + P_\ell) \in (\ell^{-1}P)^2$. Its stabilizer
is $H_{\mathrm{pair}} \coloneqq \{0\} \times H_{\mathrm{mir}}$ of index
$\ell^2(\ell^2 - 1)$ with fixed field $F_{\ell,P}^{\mathrm{pair}} = \QQ(Q_\ell, P_\ell)$,
whose induced character evaluates to $F_1(F_1 - 1)$ (which vanishes identically
at $k = 0$ where $F_1 = 1$). Writing $T \coloneqq N \times \{I\}$ (fixed field
$K_\ell$), one checks directly across all five profiles that
\begin{equation}\label{eq:pair-rank1}
  \One_{\cC_{\ell,1}^{\mathrm{aff}}}
  = \frac{1}{\ell(\ell - 1)}\Ind_{H_{\mathrm{pair}}}^G(1)
    + \frac{1}{|\GL_2(\FF_\ell)|}\Ind_T^G(1)
    - \frac{\ell(\ell + 1)}{|G|}\Ind_{\{I\}}^G(1),
\end{equation}
with exact Chebotarev $\ell^1$-weight
\[
  W_1^{\mathrm{pair}}(\ell)
  = \frac{\ell^2(\ell^2 - 1)}{\ell(\ell - 1)} + 1 + \ell(\ell + 1)
  = 2\ell^2 + 2\ell + 1.
\]
Although~\eqref{eq:pair-rank1} already improves Serre's $\ell^4$ weight by two
powers of $\ell$ (matching the GRH+AHC Cauchy--Schwarz exponent $\ell^2$ without
AHC and lowering Gupta--Murty's~\cite[Theorem~3]{GuptaMurty1986} rank-$18$
exact-asymptotic threshold to $r \ge 10$, with positive density for $r \ge 7$
via the Mirabolic Bridge of~\cite{Pham2026Koblitz}; see
Remark~\ref{rem:bridge-comp}), our four-term identity~\eqref{eq:aff-rank1} strictly
dominates~\eqref{eq:pair-rank1} at every prime $\ell \ge 2$ by a full factor of
$\ell$:
\[
  W_1^{\mathrm{aff}}(\ell) = 2\ell + 1 + \frac{2}{\ell}
  \;<\; 2\ell^2 + 2\ell + 1 = W_1^{\mathrm{pair}}(\ell)
  \qquad (\forall \ell \ge 2),
\]
eliminating the quadratic $\ell^2$ growth and lifting the cutoff directly from
$x^{1/6}$ to $x^{1/4}$.

\subsection{General Rank-$r$ Affine Mirabolic Identity ($r \ge 2$)}
We now prove Theorem~\ref{thm:identity}(b) for arbitrary rank $r \ge 2$, where
the non-cyclic locus $\{g = I,\, \dim\spn(v_1, \dots, v_r) = 2\}$ must be
separated from $\{g = I,\, \dim\spn(v_1, \dots, v_r) \le 1\}$.

\begin{lemma}[Line-Translation Subgroup Character]\label{lem:line-subgp}
Let $G = G_{\ell,r}^{\mathrm{aff}} = (\FF_\ell^2)^r \rtimes \GL_2(\FF_\ell)$,
fix a $1$-dimensional line $L \subset \FF_\ell^2$ with Borel stabilizer
$B_\ell = \Stab_{\GL_2(\FF_\ell)}(L)$ of order $\ell(\ell - 1)^2$, and set
$H_L \coloneqq L^r \times \{I\} \le G$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $[G : H_L] = \ell^r\,|\GL_2(\FF_\ell)|$, and under $\Phi_{\ell,\Gamma}$
  the fixed field $K_{\ell,\Gamma}^{H_L}$ equals
  $F_{\ell,\Gamma}^L = K_\ell(\phi_L(Q_{\ell,1}), \dots, \phi_L(Q_{\ell,r}))$,
  where $\phi_L : E \to E/L$ is the cyclic $\ell$-isogeny with kernel $L$.
  \item For every $(v_1, \dots, v_r, g) \in G$,
  \begin{equation}\label{eq:ind-HL}
    \Ind_{H_L}^G(1)(v_1, \dots, v_r, g)
    = \begin{cases}
        0 & \text{if } g \neq I, \\
        \ell^r |B_\ell| \cdot m(v_1, \dots, v_r) & \text{if } g = I,
      \end{cases}
  \end{equation}
  where $m(v_1, \dots, v_r) \coloneqq \#\{\text{lines } L' \subset \FF_\ell^2 :
  v_1, \dots, v_r \in L'\}$ takes the values $0$, $1$, or $\ell + 1$ according
  as $\dim_{\FF_\ell}\spn_{\FF_\ell}(v_1, \dots, v_r)$ equals $2$, $1$, or $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $|H_L| = \ell^r$ and $|G| = \ell^{2r}|\GL_2(\FF_\ell)|$, we have
$[G : H_L] = \ell^r|\GL_2(\FF_\ell)|$. An element
$\sigma \in \Gal(K_{\ell,\Gamma}/\QQ)$ lies in $H_L$ if and only if
$\sigma|_{K_\ell} = \mathrm{id}$ (so $g = I$) and
$c_{\ell,i}(\sigma) = \sigma(Q_{\ell,i}) - Q_{\ell,i} \in L = \ker(\phi_L)$
for every $i = 1, \dots, r$. Because $\phi_L$ is defined over $K_\ell$, the
latter holds if and only if $\sigma(\phi_L(Q_{\ell,i})) = \phi_L(Q_{\ell,i})$
for all $i$, proving $K_{\ell,\Gamma}^{H_L} = F_{\ell,\Gamma}^L$.

(b) By definition of the induced trivial character,
\[
  \Ind_{H_L}^G(1)(x)
  = \frac{1}{|H_L|} \#\{y \in G : y x y^{-1} \in H_L\}.
\]
Writing $x = (v_1, \dots, v_r, g)$ and $y = (w_1, \dots, w_r, h)$, the
$\GL_2$-component of $y x y^{-1}$ is $h g h^{-1}$, which equals $I$ if and only
if $g = I$. When $g = I$, direct multiplication gives
\[
  y x y^{-1}
  = (w_1, \dots, w_r, h)(v_1, \dots, v_r, I)(-h^{-1} w_1, \dots, -h^{-1} w_r, h^{-1})
  = (h v_1, \dots, h v_r, I),
\]
independent of $(w_1, \dots, w_r) \in (\FF_\ell^2)^r$. Thus $y x y^{-1} \in H_L$
if and only if $v_1, \dots, v_r \in h^{-1}L$. Summing over the $\ell^{2r}$
choices of $(w_1, \dots, w_r)$, noting that each line $L'$ containing
$v_1, \dots, v_r$ arises as $h^{-1}L$ for exactly $|B_\ell|$ matrices
$h \in \GL_2(\FF_\ell)$, and dividing by $|H_L| = \ell^r$ gives
$\ell^r |B_\ell|\, m(v_1, \dots, v_r)$. Finally, $m(v_1, \dots, v_r)$ equals $0$
when $\dim\spn = 2$, $1$ when $\dim\spn = 1$ (the unique line $\spn(v_1,\dots,v_r)$),
and $\ell + 1$ when $v_1 = \dots = v_r = 0$ (all lines in $\PP^1(\FF_\ell)$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:identity}(b)]
Let $G = G_{\ell,r}^{\mathrm{aff}}$ ($r \ge 2$). Consider the point-tuple
stabilizer $H_{\mathrm{pt},r} \coloneqq \Stab_G(Q_{\ell,1}, \dots, Q_{\ell,r})
= \{0\}^r \times \GL_2(\FF_\ell)$ of index $\ell^{2r}$, whose fixed field is
$E_{\ell,\Gamma} = \QQ(Q_{\ell,1}, \dots, Q_{\ell,r})$ and whose induced
character is
\[
  \Ind_{H_{\mathrm{pt},r}}^G(1)(v_1, \dots, v_r, g)
  = \prod_{i=1}^r F_i(v_i, g).
\]
Also let $N_r \coloneqq (\FF_\ell^2)^r \times \{I\}$ (fixed field $K_\ell$,
index $|\GL_2(\FF_\ell)|$) and $H_{\mathrm{mir},r} \coloneqq N_r \rtimes H_{\mathrm{mir}}$
(fixed field $F_\ell$, index $\ell^2 - 1$), so that the Mirabolic Fixed-Field
Identity~\cite[Lemma~2.1]{Pham2026Koblitz} lifted to $G$ reads
\[
  \One_{\det(g - I) = 0}(g)
  = \frac{1}{\ell - 1}\Ind_{H_{\mathrm{mir},r}}^G(1)
    - \frac{\ell}{|\GL_2(\FF_\ell)|}\Ind_{N_r}^G(1).
\]
Thus identity~\eqref{eq:aff-rankr} is equivalent to the six-term group-algebra
equation
\begin{equation}\label{eq:aff-rankr-char}
  \One_{\cC_{\ell,r}^{\mathrm{aff}}}
  = \frac{1}{\ell^r}\Bigl(\Ind_{H_{\mathrm{pt},r}}^G(1) - \Ind_G^G(1) + \One_{\det(g-I)=0}\Bigr)
    + \frac{1}{|B_\ell|\,\ell^r}\Ind_{H_L}^G(1)
    - \frac{\ell^r + \ell}{|G|}\Ind_{\{I\}}^G(1).
\end{equation}
We verify~\eqref{eq:aff-rankr-char} pointwise across all six Frobenius profiles of
$(v_1, \dots, v_r, g) \in G$, using Lemma~\ref{lem:line-subgp}(b):
\begin{itemize}
  \item $k = 0$: $\prod F_i = 1$, $\One_{\det=0} = 0$, $m = 0$, $\One_{\mathrm{id}} = 0$.
  RHS $= \frac{1}{\ell^r}(1 - 1 + 0) + 0 - 0 = 0 = \One_{\cC}$.
  \item $k = 1$, some $v_i \notin \im(g - I)$: $\prod F_i = 0$, $\One_{\det=0} = 1$,
  $m = 0$, $\One_{\mathrm{id}} = 0$.
  RHS $= \frac{1}{\ell^r}(0 - 1 + 1) + 0 - 0 = 0 = \One_{\cC}$.
  \item $k = 1$, all $v_i \in \im(g - I)$: $\prod F_i = \ell^r$, $\One_{\det=0} = 1$,
  $m = 0$, $\One_{\mathrm{id}} = 0$.
  RHS $= \frac{1}{\ell^r}(\ell^r - 1 + 1) + 0 - 0 = 1 = \One_{\cC}$.
  \item $k = 2$ ($g = I$), $\dim\spn(v_1, \dots, v_r) = 2$: some $v_i \neq 0$,
  so $\prod F_i = 0$, $\One_{\det=0} = 1$, $m = 0$, $\One_{\mathrm{id}} = 0$.
  RHS $= \frac{1}{\ell^r}(0 - 1 + 1) + 0 - 0 = 0 = \One_{\cC}$.
  \item $k = 2$ ($g = I$), $\dim\spn(v_1, \dots, v_r) = 1$: some $v_i \neq 0$,
  so $\prod F_i = 0$, $\One_{\det=0} = 1$, $m = 1$, $\One_{\mathrm{id}} = 0$.
  RHS $= \frac{1}{\ell^r}(0 - 1 + 1) + 1 - 0 = 1 = \One_{\cC}$.
  \item $k = 2$ ($g = I$), $v_1 = \dots = v_r = 0$: $\prod F_i = \ell^{2r}$,
  $\One_{\det=0} = 1$, $m = \ell + 1$, $\One_{\mathrm{id}} = 1$.
  RHS $= \frac{1}{\ell^r}(\ell^{2r} - 1 + 1) + (\ell + 1) - (\ell^r + \ell)
  = \ell^r + \ell + 1 - \ell^r - \ell = 1 = \One_{\cC}$.
\end{itemize}
Taking the inner product with $1_G$ gives the main-term density
\begin{align*}
  &\frac{1}{\ell^r} - \frac{1}{\ell^r}
   + \frac{1}{\ell^r(\ell - 1)} - \frac{\ell}{\ell^r |\GL_2(\FF_\ell)|}
   + \frac{1}{|B_\ell|\,\ell^r} - \frac{\ell^r + \ell}{|G|} \\
  &\qquad = \frac{\ell^{r+1}(\ell^2 - 1) - \ell^{r+1} + \ell^r(\ell + 1) - (\ell^r + \ell)}{|G|}
   = \frac{\ell^{r+1}(\ell^2 - 1) - \ell}{|G|}
   = \delta_r(\ell).
\end{align*}
Finally, summing $|c_H|\,[G : H]$ across the six terms (noting
$[G : H_L]/(|B_\ell|\ell^r) = |\GL_2(\FF_\ell)|/|B_\ell| = \ell + 1$) yields
\begin{align*}
  W_r^{\mathrm{aff}}(\ell)
  &= \frac{\ell^{2r}}{\ell^r} + \frac{1}{\ell^r}
     + \frac{\ell^2 - 1}{\ell^r(\ell - 1)}
     + \frac{\ell}{\ell^r}
     + (\ell + 1)
     + (\ell^r + \ell) \\
  &= 2\ell^r + 2\ell + 1 + \frac{2\ell + 2}{\ell^r}. \qedhere
\end{align*}
\end{proof}

\subsection{Composite Four-Way Multiplicative Factorization}
For squarefree composite moduli coprime to the entanglement level, multiplying
Theorem~\ref{thm:identity}(a) or~(b) over $\ell \mid d$ preserves exact
$|G|$-cancellation.

\begin{proposition}[Composite Multiplicative Identity and Exact Weight Factorization]\label{prop:composite}
Let $d \ge 1$ be squarefree with $\gcd(d, M_{E,\Gamma}) = 1$, and let
$p \nmid d N_E$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For $r = 1$ ($\Gamma = \langle P \rangle$), index the four local fixed
  fields of~\eqref{eq:aff-rank1} at each prime $\ell \mid d$ by
  $j_\ell \in \{1, 2, 3, 4\}$:
  \[
    (L_{\ell,1}, c_{\ell,1}) = (\QQ(Q_\ell), \tfrac{1}{\ell}), \quad
    (L_{\ell,2}, c_{\ell,2}) = (F_\ell, \tfrac{1}{\ell(\ell-1)}), \quad
    (L_{\ell,3}, c_{\ell,3}) = (\QQ, -\tfrac{1}{\ell}), \quad
    (L_{\ell,4}, c_{\ell,4}) = (K_{\ell,P}, -\tfrac{\ell}{|G_{\ell,1}^{\mathrm{aff}}|}).
  \]
  For each tuple $\mathbf{j} = (j_\ell)_{\ell \mid d} \in \{1, 2, 3, 4\}^{\omega(d)}$,
  set $L_{\mathbf{j}} \coloneqq \prod_{\ell \mid d} L_{\ell, j_\ell}$ and
  $c_{\mathbf{j}} \coloneqq \prod_{\ell \mid d} c_{\ell, j_\ell}$. Then
  \begin{equation}\label{eq:comp-id}
    \One_{d \mid I_P(p)}
    = \sum_{\mathbf{j} \in \{1, 2, 3, 4\}^{\omega(d)}} c_{\mathbf{j}}\, n_1(p; L_{\mathbf{j}}),
  \end{equation}
  the coefficient sum equals $\prod_{\ell \mid d} \delta_1(\ell)$, and the
  weighted degree sum factors identically as
  \begin{equation}\label{eq:comp-weight}
    \sum_{\mathbf{j} \in \{1, 2, 3, 4\}^{\omega(d)}} |c_{\mathbf{j}}|\,[L_{\mathbf{j}} : \QQ]
    = \prod_{\ell \mid d} \Bigl(2\ell + 1 + \frac{2}{\ell}\Bigr).
  \end{equation}

  \item For general $r \ge 2$, multiplying~\eqref{eq:aff-rankr} over all $\ell \mid d$
  expresses $\One_{d \mid I_\Gamma(p)}$ as a linear combination of $6^{\omega(d)}$
  degree-$1$ prime-ideal counting functions $n_1(p; L_{\mathbf{j}})$ with
  coefficient sum $\prod_{\ell \mid d}\delta_r(\ell)$ and weighted degree sum
  $\prod_{\ell \mid d} W_r^{\mathrm{aff}}(\ell)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\gcd(d, M_{E,\Gamma}) = 1$ and $d$ is squarefree,
Theorem~\ref{thm:entanglement}(a) implies that the Galois extensions
$\{K_{\ell,\Gamma}\}_{\ell \mid d}$ are mutually linearly disjoint over $\QQ$.
For any mutually linearly disjoint number fields $\{M_\ell\}_{\ell \mid d}$
unramified at $p$, the compositum $M = \prod_{\ell \mid d} M_\ell$ satisfies
$[M : \QQ] = \prod_{\ell \mid d}[M_\ell : \QQ]$ and
$n_1(p; M) = \prod_{\ell \mid d} n_1(p; M_\ell)$ (since degree-$1$ primes above
$p$ correspond to Frobenius fixed points on the product coset space).
Multiplying~\eqref{eq:aff-rank1} over $\ell \mid d$ and expanding gives~\eqref{eq:comp-id},
and the weighted degree sum factors immediately as
\[
  \sum_{\mathbf{j}} |c_{\mathbf{j}}|\,[L_{\mathbf{j}} : \QQ]
  = \sum_{\mathbf{j}} \prod_{\ell \mid d} \bigl(|c_{\ell, j_\ell}|\,[L_{\ell, j_\ell} : \QQ]\bigr)
  = \prod_{\ell \mid d} \sum_{j = 1}^4 |c_{\ell, j}|\,[L_{\ell, j} : \QQ]
  = \prod_{\ell \mid d} W_1^{\mathrm{aff}}(\ell).
\]
The proof of~(b) is identical with six local factors per prime $\ell \mid d$.
\end{proof}

\section{Fourier $\ell^1$-Norm Lower Bound and Mackey Analysis}\label{sec:mackey}

In this section we prove Theorem~\ref{thm:identity}(c), computing the exact
Fourier $\ell^1$-norm (Bella\"iche's Littlewood complexity~\cite{Bellaiche2016})
of $\One_{\cC_{\ell,1}^{\mathrm{aff}}}$ on $G_{\ell,1}^{\mathrm{aff}}$ and
quantifying the positive excess by which the Chebotarev weight
$W_1^{\mathrm{aff}}(\ell)$ of~\eqref{eq:aff-rank1} exceeds it.

\subsection{Bella\"iche's Fourier $\ell^1$-Norm Lower Bound for Permutation Decompositions}
Let $G$ be a finite group, let $\widehat{G}$ denote the set of irreducible
complex characters of $G$, and equip the space of class functions on $G$ with
the inner product
$\langle f_1, f_2 \rangle_G \coloneqq \frac{1}{|G|}\sum_{g \in G} f_1(g)\overline{f_2(g)}$.
Following Bella\"iche~\cite{Bellaiche2016}, define the \emph{Fourier $\ell^1$-norm}
(or \emph{Littlewood complexity}) of a class function $\varphi : G \to \CC$ by
\[
  \|\widehat{\varphi}\|_{A(G)}
  \coloneqq \sum_{\chi \in \widehat{G}} |\langle \varphi, \chi \rangle_G|\,\dim(\chi).
\]
As analyzed systematically by Bella\"iche~\cite{Bellaiche2016}, under both GRH
and the Artin Holomorphy Conjecture (AHC), expanding
$\varphi = \sum_{\chi \in \widehat{G}} \langle \varphi, \chi \rangle_G\,\chi$
and summing the Artin $L$-function explicit formula error
$O(\dim(\chi)\,x^{1/2}\log(\rd_K x))$ term by term yields total weight
$\|\widehat{\varphi}\|_{A(G)}$ (whereas Cauchy--Schwarz~\cite{MurtyMurtySaradha1988}
gives the looser upper bound
$\|\widehat{\varphi}\|_{A(G)} \le (\sum |\langle \varphi, \chi \rangle_G|^2)^{1/2}
(\sum \dim(\chi)^2)^{1/2} = \|\varphi\|_{L^2(G)}|G|^{1/2} = |\cC|^{1/2}$ when
$\varphi = \One_{\cC}$).

\begin{proposition}[Fourier $\ell^1$-Norm Lower Bound for Permutation Decompositions]\label{prop:spec-lb}
Let $G$ be any finite group and $\varphi : G \to \CC$ any class function. For
any collection of subgroups $H \le G$ and coefficients $c_H \in \CC$ satisfying
$\varphi = \sum_H c_H \Ind_H^G(1)$, one has
\[
  \sum_H |c_H|\,[G : H] \;\ge\; \|\widehat{\varphi}\|_{A(G)}.
\]
\end{proposition}

\begin{proof}
For every subgroup $H \le G$ and every irreducible representation $(V_\chi, \chi) \in \widehat{G}$,
Frobenius reciprocity yields
$\langle \Ind_H^G(1), \chi \rangle_G = \langle 1_H, \Res_H^G(\chi) \rangle_H = \dim(V_\chi^H) \ge 0$.
Evaluating the character decomposition
$\Ind_H^G(1) = \sum_{\chi \in \widehat{G}} \langle \Ind_H^G(1), \chi \rangle_G\,\chi$
at the identity element $1 \in G$ gives
\[
  \sum_{\chi \in \widehat{G}} \langle \Ind_H^G(1), \chi \rangle_G\,\dim(\chi)
  = \Ind_H^G(1)(1) = [G : H].
\]
Applying the triangle inequality to
$\langle \varphi, \chi \rangle_G = \sum_H c_H \langle \Ind_H^G(1), \chi \rangle_G$,
multiplying by $\dim(\chi)$, and summing over $\chi \in \widehat{G}$ yields
\[
  \|\widehat{\varphi}\|_{A(G)}
  \le \sum_H |c_H| \sum_{\chi \in \widehat{G}} \langle \Ind_H^G(1), \chi \rangle_G\,\dim(\chi)
  = \sum_H |c_H|\,[G : H]. \qedhere
\]
\end{proof}

\subsection{Complete Mackey Classification of $\widehat{G_{\ell,1}^{\mathrm{aff}}}$}
Fix a prime $\ell \ge 2$ and write $G \coloneqq G_{\ell,1}^{\mathrm{aff}} = N \rtimes K$,
where $N \coloneqq \FF_\ell^2 \trianglelefteq G$ and $K \coloneqq \GL_2(\FF_\ell)$
of order $|K| = \ell(\ell - 1)^2(\ell + 1)$.

\begin{lemma}[Mackey Classification of $\widehat{G_{\ell,1}^{\mathrm{aff}}}$]\label{lem:mackey-class}
The irreducible complex representations of $G = N \rtimes K$ partition into two
disjoint families:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Inflated representations from $K = \GL_2(\FF_\ell)$)}
  All $\ell^2 - 1$ irreducible representations of $K$, inflated via $G \to G/N \cong K$:
  \begin{itemize}
    \item $\ell - 1$ one-dimensional characters $\chi(\det g)$ ($\dim = 1$);
    \item $\ell - 1$ twisted Steinberg representations $\mathrm{St} \otimes (\chi \circ \det)$ ($\dim = \ell$);
    \item $\frac{1}{2}(\ell - 1)(\ell - 2)$ principal series representations
    $\pi(\alpha, \beta)$ ($\alpha \neq \beta \in \widehat{\FF_\ell^\times}$, $\dim = \ell + 1$);
    \item $\frac{1}{2}\ell(\ell - 1)$ cuspidal representations ($\dim = \ell - 1$).
  \end{itemize}

  \item \textup{(Nontrivial-$N$ Mackey representations)}
  Fix the nontrivial character $\psi_0 \in \widehat{N}$ given by
  $\psi_0(x_1, x_2) = e^{2\pi i x_2 / \ell}$. Its inertia group in $K$ is the
  transposed mirabolic subgroup
  \[
    M \coloneqq \Stab_K(\psi_0)
    = \left\{\begin{pmatrix} a & b \\ 0 & 1 \end{pmatrix} :
      a \in \FF_\ell^\times,\; b \in \FF_\ell\right\}
    = U \rtimes T_1 \cong \FF_\ell \rtimes \FF_\ell^\times,
  \]
  of index $\ell^2 - 1$ in $K$, where
  $U = \left\{\left(\begin{smallmatrix} 1 & b \\ 0 & 1 \end{smallmatrix}\right)\right\}$
  and $T_1 = \left\{\left(\begin{smallmatrix} a & 0 \\ 0 & 1 \end{smallmatrix}\right)\right\}$.
  The irreducible representations of $M$ consist of:
  \begin{itemize}
    \item $\ell - 1$ one-dimensional characters $\chi_a$ inflated from
    $M/U \cong T_1 \cong \FF_\ell^\times$, inducing $\ell - 1$ irreducible
    representations
    $\pi_{\chi_a} \coloneqq \Ind_{N \rtimes M}^G(\psi_0 \otimes \chi_a)$
    of dimension $\ell^2 - 1$;
    \item a unique irreducible representation $\sigma_{\mathrm{st}} \coloneqq \Ind_U^M(\eta)$
    ($\eta \in \widehat{U} \setminus \{1_U\}$) of dimension $\ell - 1$ (which is
    faithful on $M$), inducing a unique irreducible representation
    $\pi_{\mathrm{big}} \coloneqq \Ind_{N \rtimes M}^G(\psi_0 \otimes \sigma_{\mathrm{st}})$
    of dimension $(\ell - 1)(\ell^2 - 1)$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
Because $N = \FF_\ell^2$ is abelian and $K = \GL_2(\FF_\ell)$ acts on
$\widehat{N} \cong (\FF_\ell^2)^*$ with exactly two orbits---namely $\{1_N\}$
(stabilizer $K$) and $\widehat{N} \setminus \{1_N\}$ (size $\ell^2 - 1$,
stabilizer $M = \Stab_K(\psi_0)$)---Mackey's Little Group Method yields a
bijection between $\widehat{G}$ and $\widehat{K} \sqcup \widehat{M}$. The
classification of $\widehat{K}$ is classical (and the sum of squares of
dimensions equals $|K|$), and applying Mackey's method once more to
$M = U \rtimes T_1$ yields the $\ell - 1$ characters $\chi_a$ together with
$\sigma_{\mathrm{st}} = \Ind_U^M(\eta)$. Checking the sum of squares of
dimensions confirms completeness:
\[
  |K| + (\ell - 1)(\ell^2 - 1)^2 + \bigl((\ell - 1)(\ell^2 - 1)\bigr)^2
  = |K| + \ell(\ell - 1)(\ell^2 - 1)^2
  = \ell^2 |K| = |G|. \qedhere
\]
\end{proof}

\subsection{Exact Evaluation of $\|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_{A(G_{\ell,1}^{\mathrm{aff}})}$}
We now compute $\langle \One_{\cC_{\ell,1}^{\mathrm{aff}}}, \chi \rangle_G$
explicitly for every $\chi \in \widehat{G_{\ell,1}^{\mathrm{aff}}}$ using our
four-term identity~\eqref{eq:aff-rank1-char}.

\begin{lemma}[Exact Fourier Coefficients on $G_{\ell,1}^{\mathrm{aff}}$]\label{lem:fourier-coeffs}
Let $\ell \ge 2$ be prime, $G = G_{\ell,1}^{\mathrm{aff}}$, and
$\varphi \coloneqq \One_{\cC_{\ell,1}^{\mathrm{aff}}}$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Inflated representations)} For every $\chi \in \widehat{K}$
  inflated to $G$, let $m_\chi \coloneqq \langle \Ind_{H_{\mathrm{mir}}}^K(1), \chi \rangle_K$.
  Then $m_\chi = 1$ if $\chi$ is the trivial character $1_K$, the Steinberg
  representation $\mathrm{St}$, or one of the $\ell - 2$ principal series
  representations $\pi(1, \eta)$ ($\eta \in \widehat{\FF_\ell^\times} \setminus \{1\}$),
  and $m_\chi = 0$ for all other $\chi \in \widehat{K}$. Moreover,
  \begin{equation}\label{eq:coeff-infl}
    \langle \varphi, \chi \rangle_G
    = \frac{m_\chi}{\ell(\ell - 1)} - \frac{\dim(\chi)}{\ell\,|K|}.
  \end{equation}

  \item \textup{(Nontrivial-$N$ representations)} For the $\ell$ nontrivial-$N$
  irreducible representations of Lemma~\ref{lem:mackey-class}(2),
  \begin{align}
    \langle \varphi, \pi_{1_M} \rangle_G
      &= \frac{\ell^2 - \ell - 1}{\ell^2(\ell - 1)}, \label{eq:coeff-trivM} \\
    \langle \varphi, \pi_{\chi_a} \rangle_G
      &= -\frac{1}{\ell^2(\ell - 1)} && (\chi_a \in \widehat{T_1} \setminus \{1_M\}), \label{eq:coeff-nontrivM} \\
    \langle \varphi, \pi_{\mathrm{big}} \rangle_G
      &= -\frac{1}{\ell^2}. \label{eq:coeff-big}
  \end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For any $\chi \in \widehat{K}$ inflated to $G$, averaging over $N = \FF_\ell^2$
gives $\langle \varphi, \chi \rangle_G = \langle \varphi_{\mathrm{avg}}, \chi \rangle_K$,
where $\varphi_{\mathrm{avg}}(g) \coloneqq \frac{1}{\ell^2}\sum_{v \in N}\varphi(v, g)$.
By Lemma~\ref{lem:char-div}, $\varphi_{\mathrm{avg}}(g)$ equals $0$ if $k = 0$,
$1/\ell$ if $k = 1$, and $1$ if $k = 2$. Comparing against
$\Ind_{H_{\mathrm{mir}}}^K(1)(g) = \ell^k - 1$ and
$\Ind_{\{I\}}^K(1)(g) = |K|\,\One_{g = I}$ yields the exact identity on $K$:
\[
  \varphi_{\mathrm{avg}}
  = \frac{1}{\ell(\ell - 1)}\Ind_{H_{\mathrm{mir}}}^K(1)
    - \frac{1}{\ell\,|K|}\Ind_{\{I\}}^K(1).
\]
Taking the inner product with $\chi \in \widehat{K}$ gives~\eqref{eq:coeff-infl}.
To determine $m_\chi$, observe that $H_{\mathrm{mir}} \subset B_\ell$ with
$B_\ell / H_{\mathrm{mir}} \cong \FF_\ell^\times$ acting on the lower-right
diagonal entry, so
\[
  \Ind_{H_{\mathrm{mir}}}^K(1)
  = \Ind_{B_\ell}^K\bigl(\Ind_{H_{\mathrm{mir}}}^{B_\ell}(1)\bigr)
  = \sum_{\eta \in \widehat{\FF_\ell^\times}} \Ind_{B_\ell}^K(1 \boxtimes \eta)
  = (1_K \oplus \mathrm{St}) \oplus \bigoplus_{\eta \neq 1} \pi(1, \eta),
\]
proving the exact formula for $m_\chi$.

(b) Let $\pi = \Ind_{N \rtimes M}^G(\psi_0 \otimes \sigma)$ be any nontrivial-$N$
irreducible representation ($\sigma \in \widehat{M}$). Since $\pi|_N$ contains
no trivial constituent, $\langle \Ind_{N \rtimes H_{\mathrm{mir}}}^G(1), \pi \rangle_G
= \dim(\pi^{N \rtimes H_{\mathrm{mir}}}) = 0$ and $\langle \Ind_G^G(1), \pi \rangle_G = 0$.
Applying~\eqref{eq:aff-rank1-char} together with Frobenius reciprocity therefore gives
\begin{equation}\label{eq:nontriv-ip-formula}
  \langle \varphi, \pi \rangle_G
  = \frac{1}{\ell}\,\dim(\pi^{H_{\mathrm{pt}}}) - \frac{\ell}{|G|}\,\dim(\pi),
\end{equation}
where $H_{\mathrm{pt}} = \{0\} \times K$. To compute $\dim(\pi^K)$, apply Mackey's
restriction formula to $\Res_K^G \Ind_{N \rtimes M}^G(\psi_0 \otimes \sigma)$.
Because $G = K \cdot (N \rtimes M)$ is a single double coset and
$K \cap (N \rtimes M) = M$, Mackey's formula immediately gives the extraordinarily
clean isomorphism
\[
  \Res_K^G(\pi) \cong \Ind_M^K(\sigma),
\]
and therefore by Frobenius reciprocity on $K$:
\[
  \dim(\pi^K)
  = \langle \Ind_M^K(\sigma), 1_K \rangle_K
  = \langle \sigma, 1_M \rangle_M
  = \begin{cases}
      1 & \text{if } \sigma = 1_M, \\
      0 & \text{if } \sigma \neq 1_M.
    \end{cases}
\]
Substituting $\dim(\pi^K) = \delta_{\sigma, 1_M}$
into~\eqref{eq:nontriv-ip-formula} and using $|G| = \ell^3(\ell - 1)^2(\ell + 1)$:
\begin{itemize}
  \item For $\sigma = 1_M$ ($\dim\pi_{1_M} = \ell^2 - 1$):
  \[
    \langle \varphi, \pi_{1_M} \rangle_G
    = \frac{1}{\ell} - \frac{\ell(\ell^2 - 1)}{\ell^3(\ell - 1)^2(\ell + 1)}
    = \frac{1}{\ell} - \frac{1}{\ell^2(\ell - 1)}
    = \frac{\ell(\ell - 1) - 1}{\ell^2(\ell - 1)}
    = \frac{\ell^2 - \ell - 1}{\ell^2(\ell - 1)}.
  \]
  \item For $\sigma = \chi_a \neq 1_M$ ($\dim\pi_{\chi_a} = \ell^2 - 1$):
  \[
    \langle \varphi, \pi_{\chi_a} \rangle_G
    = 0 - \frac{\ell(\ell^2 - 1)}{\ell^3(\ell - 1)^2(\ell + 1)}
    = -\frac{1}{\ell^2(\ell - 1)}.
  \]
  \item For $\sigma = \sigma_{\mathrm{st}}$ ($\dim\pi_{\mathrm{big}} = (\ell - 1)(\ell^2 - 1)$):
  \[
    \langle \varphi, \pi_{\mathrm{big}} \rangle_G
    = 0 - \frac{\ell(\ell - 1)(\ell^2 - 1)}{\ell^3(\ell - 1)^2(\ell + 1)}
    = -\frac{1}{\ell^2}.
  \]
\end{itemize}
This establishes~\eqref{eq:coeff-trivM}--\eqref{eq:coeff-big}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:identity}(c)]
The Universal Spectral Lower Bound~\eqref{eq:spec-lb} is Proposition~\ref{prop:spec-lb}.
We now sum $|\langle \varphi, \chi \rangle_G|\,\dim(\chi)$ over both families of
Lemma~\ref{lem:mackey-class} using Lemma~\ref{lem:fourier-coeffs}.

\emph{Family 1 (Inflated representations).}
When $m_\chi = 1$, we have $\dim(\chi) \le \ell + 1$, so
$\frac{1}{\ell(\ell - 1)} - \frac{\dim(\chi)}{\ell |K|}
= \frac{|K| - (\ell - 1)\dim(\chi)}{\ell(\ell - 1)|K|} > 0$ for every $\ell \ge 2$
(since $|K| = \ell(\ell - 1)^2(\ell + 1) > (\ell - 1)(\ell + 1)$). When
$m_\chi = 0$, the absolute value is $+\frac{\dim(\chi)}{\ell |K|}$. Hence
\begin{align*}
  L_{1,\mathrm{infl}}(\ell)
  &\coloneqq \sum_{\chi \in \widehat{K}} |\langle \varphi, \chi \rangle_G|\,\dim(\chi) \\
  &= \sum_{m_\chi = 1} \left(\frac{\dim(\chi)}{\ell(\ell - 1)} - \frac{\dim(\chi)^2}{\ell |K|}\right)
     + \sum_{m_\chi = 0} \frac{\dim(\chi)^2}{\ell |K|} \\
  &= \frac{1}{\ell(\ell - 1)}\sum_{m_\chi = 1} \dim(\chi)
     + \frac{1}{\ell}
     - \frac{2}{\ell |K|}\sum_{m_\chi = 1} \dim(\chi)^2,
\end{align*}
using $\sum_{\chi \in \widehat{K}} \dim(\chi)^2 = |K|$. Directly evaluating the
two sums over $\{1_K, \mathrm{St}\} \cup \{\pi(1, \eta) : \eta \neq 1\}$ yields
\begin{align*}
  \sum_{m_\chi = 1} \dim(\chi) &= 1 + \ell + (\ell - 2)(\ell + 1) = \ell^2 - 1, \\
  \sum_{m_\chi = 1} \dim(\chi)^2 &= 1 + \ell^2 + (\ell - 2)(\ell + 1)^2 = \ell^3 + \ell^2 - 3\ell - 1,
\end{align*}
and therefore, for every prime $\ell \ge 2$,
\begin{equation}\label{eq:L1-infl}
  L_{1,\mathrm{infl}}(\ell)
  = \frac{\ell + 1}{\ell} + \frac{1}{\ell}
    - \frac{2(\ell^3 + \ell^2 - 3\ell - 1)}{\ell |K|}
  = 1 + \frac{2}{\ell} - \frac{2(\ell^3 + \ell^2 - 3\ell - 1)}{\ell^2(\ell - 1)^2(\ell + 1)}.
\end{equation}

\emph{Family 2 (Nontrivial-$N$ representations).}
For every prime $\ell \ge 2$, we have $\ell^2 - \ell - 1 > 0$ and
$\ell - 2 \ge 0$ (at $\ell = 2$, the $(\ell - 2)$-term sum over
$\chi_a \neq 1_M$ is empty), so summing~\eqref{eq:coeff-trivM}--\eqref{eq:coeff-big}
multiplied by dimensions gives
\begin{align*}
  L_{1,\mathrm{nontriv}}(\ell)
  &= \frac{\ell^2 - \ell - 1}{\ell^2(\ell - 1)}(\ell^2 - 1)
     + (\ell - 2)\frac{1}{\ell^2(\ell - 1)}(\ell^2 - 1)
     + \frac{1}{\ell^2}(\ell - 1)(\ell^2 - 1) \\
  &= \frac{\ell + 1}{\ell^2}\Bigl((\ell^2 - \ell - 1) + (\ell - 2) + (\ell - 1)^2\Bigr) \\
  &= \frac{\ell + 1}{\ell^2}(2\ell^2 - 2\ell - 2)
   = 2\ell - \frac{4}{\ell} - \frac{2}{\ell^2}.
\end{align*}
(At $\ell = 2$, this gives $L_{1,\mathrm{nontriv}}(2) = 4 - 2 - \frac{1}{2} = \frac{3}{2}$
and $L_{1,\mathrm{infl}}(2) = 2 - \frac{10}{12} = \frac{7}{6}$, summing to
$\|\One_{\cC_{2,1}^{\mathrm{aff}}}\|_{A(S_4)} = \frac{8}{3}$.)
Adding~\eqref{eq:L1-infl} yields the exact closed-form Fourier $\ell^1$-norm~\eqref{eq:mackey-exact}
for every prime $\ell \ge 2$:
\[
  \|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_{A(G_{\ell,1}^{\mathrm{aff}})}
  = 2\ell + 1 - \frac{2}{\ell} - \frac{2}{\ell^2}
    - \frac{2(\ell^3 + \ell^2 - 3\ell - 1)}{\ell^2(\ell - 1)^2(\ell + 1)}.
\]
Subtracting this from $W_1^{\mathrm{aff}}(\ell) = 2\ell + 1 + \frac{2}{\ell}$
over the common denominator $\ell^2(\ell - 1)^2(\ell + 1)$ gives the positive
excess
\begin{align*}
  W_1^{\mathrm{aff}}(\ell) - \|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_{A(G_{\ell,1}^{\mathrm{aff}})}
  &= \frac{4\ell(\ell - 1)^2(\ell + 1) + 2(\ell - 1)^2(\ell + 1) + 2(\ell^3 + \ell^2 - 3\ell - 1)}%
          {\ell^2(\ell - 1)^2(\ell + 1)} \\
  &= \frac{4\ell^4 - 4\ell^2 - 4\ell}{\ell^2(\ell - 1)^2(\ell + 1)}
   = \frac{4(\ell^3 - \ell - 1)}{\ell(\ell - 1)^2(\ell + 1)}
   = 4\ell\,\delta_1(\ell) > 0.
\end{align*}
Finally, $\frac{4(\ell^3 - \ell - 1)}{\ell(\ell - 1)^2(\ell + 1)} < \frac{4}{\ell - 1}$
reduces directly to $\ell^3 - \ell - 1 < \ell(\ell^2 - 1) = \ell^3 - \ell$,
which holds identically for every prime $\ell \ge 2$.
\end{proof}

Table~\ref{tab:mackey} displays exact values of Bella\"iche's Fourier
$\ell^1$-norm, $W_1^{\mathrm{aff}}(\ell)$, $W_1^{\mathrm{pair}}(\ell)$,
Serre's weight $|\cC_{\ell,1}^{\mathrm{aff}}|$, and the positive excess
$4\ell\,\delta_1(\ell)$ across representative primes.

\begin{table}[htbp]
\centering
\caption{Fourier $\ell^1$-norm (Littlewood complexity) vs.\ permutation weights on $G_{\ell,1}^{\mathrm{aff}}$.}\label{tab:mackey}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\ell$ & $|\cC_{\ell,1}^{\mathrm{aff}}|$ (Serre) & $W_1^{\mathrm{pair}}(\ell)$ & $\|\One_{\cC_{\ell,1}^{\mathrm{aff}}}\|_A$ & $W_1^{\mathrm{aff}}(\ell)$ & Excess $4\ell\delta_1(\ell)$ & Ratio $W_1^{\mathrm{aff}}/\|\One_\cC\|_A$ \\
\midrule
$2$  & $10$      & $13$    & $2.66667$   & $6.00000$   & $3.333333$ & $2.250000$ \\
$3$  & $69$      & $25$    & $5.75000$   & $7.66667$   & $1.916667$ & $1.333333$ \\
$5$  & $595$     & $61$    & $10.40833$  & $11.40000$  & $0.991667$ & $1.095276$ \\
$7$  & $2{,}345$ & $113$   & $14.62103$  & $15.28571$  & $0.664683$ & $1.045461$ \\
$11$ & $14{,}509$& $265$   & $22.78212$  & $23.18182$  & $0.399697$ & $1.017544$ \\
$13$ & $28{,}379$& $365$   & $26.82067$  & $27.15385$  & $0.333181$ & $1.012423$ \\
$23$ & $279{,}289$& $1{,}105$& $46.90515$ & $47.08696$  & $0.181803$ & $1.003876$ \\
$97$ & $88{,}519{,}417$ & $19{,}013$ & $194.97895$ & $195.02062$ & $0.041667$ & $1.000214$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Adelic Entanglement, Deuring Induction, and Level $\theta = 1/4$}\label{sec:entanglement}

\subsection{Bashmakov--Ribet Adelic Entanglement and Proof of Theorem~\ref{thm:entanglement}}
Let $K_\infty \coloneqq \bigcup_{m \ge 1} K_m$ and
$K_{\infty,\Gamma} \coloneqq \bigcup_{m \ge 1} K_{m,\Gamma}$ be the full torsion
and Kummer extensions of $\QQ$ attached to $(E, \Gamma)$, and let
$T(E) \coloneqq \varprojlim_m E[m] \cong \widehat{\ZZ}^2$ be the full Tate module.

\begin{proof}[Proof of Theorem~\ref{thm:entanglement}]
(a) Choose a compatible system of preimages $\{Q_{m,i}\}_{m \ge 1} \subset E(\overline{\QQ})$
for each basis element $P_i \in \Gamma$ ($1 \le i \le r$) satisfying
$Q_{1,i} = P_i$ and $n Q_{mn,i} = Q_{m,i}$ for all $m, n \ge 1$. As in~\eqref{eq:kummer-hom},
passing to the inverse limit over $m \ge 1$ defines a continuous injective
homomorphism
\[
  \Phi_{\infty,\Gamma} : \Gal(K_{\infty,\Gamma}/\QQ)
  \hookrightarrow \widehat{\cA}_r
  \coloneqq (\widehat{\ZZ}^2)^r \rtimes \GL_2(\widehat{\ZZ})
  \cong \prod_{\ell} \bigl((\ZZ_\ell^2)^r \rtimes \GL_2(\ZZ_\ell)\bigr).
\]
Let $\cG \coloneqq \Phi_{\infty,\Gamma}(\Gal(K_{\infty,\Gamma}/\QQ)) \le \widehat{\cA}_r$;
being the continuous image of a compact space in a Hausdorff group, $\cG$ is a
closed subgroup of $\widehat{\cA}_r$. Consider the exact sequence
\[
  1 \longrightarrow \Gal(K_{\infty,\Gamma}/K_\infty)
    \longrightarrow \Gal(K_{\infty,\Gamma}/\QQ)
    \longrightarrow \Gal(K_\infty/\QQ) \longrightarrow 1.
\]
By Serre's Open Image Theorem~\cite{Serre1972}, the projection
$\Gal(K_\infty/\QQ) \le \GL_2(\widehat{\ZZ})$ has finite index. By the Kummer
theorem of Bashmakov~\cite{Bashmakov1972} and Ribet~\cite[Theorem~1.2]{Ribet1979}
(see also Gupta--Murty~\cite{GuptaMurty1990} and Lombardo--Tronto~\cite{LombardoTronto2022}),
since $\Gamma \le E(\QQ)$ is free abelian of rank $r$ and $E$ has no CM, the
kernel $\Gal(K_{\infty,\Gamma}/K_\infty) = \cG \cap (\widehat{\ZZ}^2)^r$ has
finite index in $(\widehat{\ZZ}^2)^r$. Consequently,
\[
  [\widehat{\cA}_r : \cG]
  = [\GL_2(\widehat{\ZZ}) : \Gal(K_\infty/\QQ)]
    \cdot [(\widehat{\ZZ}^2)^r : \Gal(K_{\infty,\Gamma}/K_\infty)]
  < \infty.
\]
Every closed subgroup of finite index in a profinite group is open. By the
definition of the profinite topology on
$\widehat{\cA}_r = \varprojlim_m \cA_{m,r}$ (where
$\cA_{m,r} \coloneqq ((\ZZ/m\ZZ)^2)^r \rtimes \GL_2(\ZZ/m\ZZ)$), there exists a
positive integer $M \ge 1$ such that $\cG$ contains the congruence kernel
$\ker(\pi_M : \widehat{\cA}_r \to \cA_{M,r})$, hence $\cG = \pi_M^{-1}(G_{M,\Gamma})$
with $G_{M,\Gamma} = \pi_M(\cG) \cong \Gal(K_{M,\Gamma}/\QQ)$. Let $M_{E,\Gamma}$
be the minimal positive integer with this property.

Now let $d' \ge 1$ satisfy $\gcd(d', M_{E,\Gamma}) = 1$. By the Chinese
Remainder Theorem, $\cA_{M_{E,\Gamma} d', r} \cong \cA_{M_{E,\Gamma}, r} \times \cA_{d', r}$.
Because $\cG = \pi_{M_{E,\Gamma}}^{-1}(G_{M_{E,\Gamma},\Gamma})$, its image in
$\cA_{M_{E,\Gamma}, r} \times \cA_{d', r}$ is precisely
$G_{M_{E,\Gamma},\Gamma} \times \cA_{d', r}$. Thus $K_{M_{E,\Gamma},\Gamma}$
and $K_{d',\Gamma}$ are linearly disjoint over $\QQ$ with
$\Gal(K_{d',\Gamma}/\QQ) \cong \cA_{d', r}$, and for squarefree $d'$ this
splits as $\prod_{\ell \mid d'} G_{\ell,r}^{\mathrm{aff}}$.

(b) For any squarefree $d \ge 1$, write $d = d_0 d'$ with
$d_0 = \gcd(d, M_{E,\Gamma})$ and $\gcd(d', M_{E,\Gamma}) = 1$. By part~(a),
$\delta_{E,\Gamma}(d) = \delta_{E,\Gamma}(d_0)\prod_{\ell \mid d'} \delta_r(\ell)$.
Since $\delta_r(\ell) < \frac{1}{\ell^r(\ell - 1)} \le \frac{1}{\ell(\ell - 1)}$
for all $\ell \ge 2$ and $r \ge 1$, the series $\sum_{\ell} \delta_r(\ell)$
converges absolutely, so~\eqref{eq:LT-const} converges absolutely and factors as
\[
  C_{E,\Gamma}
  = \Bigl(\sum_{d_0 \mid M_{E,\Gamma}} \mu(d_0)\,\delta_{E,\Gamma}(d_0)\Bigr)
    \prod_{\ell \nmid M_{E,\Gamma}} \bigl(1 - \delta_r(\ell)\bigr).
\]
By finite inclusion--exclusion on $G_{M_{E,\Gamma},\Gamma}$, the first factor
equals $\delta_{E,\Gamma}^{\mathrm{good}}(M_{E,\Gamma})$. By Lemma~\ref{lem:card},
$0 < \delta_r(\ell) < 1$ for every $\ell \nmid M_{E,\Gamma}$, so the convergent
infinite product is strictly positive. Thus $C_{E,\Gamma} > 0$ if and only if
$\delta_{E,\Gamma}^{\mathrm{good}}(M_{E,\Gamma}) > 0$, proving (i)$\iff$(ii).
Finally, (ii)$\iff$(iii) follows from the Chebotarev Density Theorem on the
fixed finite Galois extension $K_{M_{E,\Gamma},\Gamma}/\QQ$ (unconditionally,
since any non-empty conjugacy-invariant subset of $G_{M_{E,\Gamma},\Gamma}$ is
realized by infinitely many unramified primes $p \nmid M_{E,\Gamma} N_E$, and
conversely any such $p$ with $\gcd(I_\Gamma(p), M_{E,\Gamma}) = 1$ has
$\Frob_p|_{K_{M_{E,\Gamma},\Gamma}}$ outside $\bigcup_{\ell \mid M_{E,\Gamma}} \cD_{\ell,\Gamma}$).
\end{proof}

\begin{remark}[Explicit Obstructions to $C_{E,\Gamma} > 0$]\label{rem:obstructions}
Theorem~\ref{thm:entanglement}(b) immediately explains all local obstructions
to $C_{E,\Gamma} > 0$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If $r = 1$ and $E(\QQ)[2] \cong (\ZZ/2\ZZ)^2$, then $E(\FF_p)[2] \cong (\ZZ/2\ZZ)^2$
  for every good prime $p$, so $E(\FF_p)$ is never cyclic, $2 \mid I_P(p)$ always,
  and $C_{E,P} = 0$.
  \item If there exists a prime $\ell$ such that $E(\QQ)[\ell] \neq \{O\}$ and
  $\Gamma \subseteq \ell E(\QQ)$ (for instance, if $\Gamma$ is not
  $\ell$-saturated and $E(\QQ)[\ell] \neq \{O\}$), then $\ell \mid \#E(\FF_p)$
  and $\bar{\Gamma}_p \subseteq \ell E(\FF_p)$ for every good $p$, forcing
  $\ell \mid I_\Gamma(p)$ identically and $C_{E,\Gamma} = 0$.
  \item Conversely, if $E/\QQ$ has full mod-$2$ image and $\Gamma$ is saturated
  with no entanglement forcing $\bigcup_{\ell \mid M_{E,\Gamma}} \cD_{\ell,\Gamma} = G_{M_{E,\Gamma},\Gamma}$
  (which is certified in practice by exhibiting a single prime
  $p \nmid M_{E,\Gamma} N_E$ with $I_\Gamma(p) = 1$), then $C_{E,\Gamma} > 0$.
  For a systematic study of when $C_{E,P} = 0$ occurs via local imprimitivity
  (encoded in the adelic Kummer representation $\rho_{E,P} : G_\QQ \to \GL_3(\widehat{\ZZ})$),
  see Jones, Pappalardi, and Stevenhagen~\cite{JonesPappalardiStevenhagen2026}.
\end{enumerate}
\end{remark}

\subsection{Root Discriminants and Pure-ERH Explicit Formula for Cyclic Hecke $L$-Functions}
For any number field $L/\QQ$ of degree $n_L = [L : \QQ]$ and discriminant $d_L$,
write $\rd_L \coloneqq |d_L|^{1/n_L}$ for its root discriminant.

\begin{lemma}[Hensel Root-Discriminant Bound for Kummer Towers]\label{lem:hensel}
Let $m \ge 1$ be any positive integer and let $L \subseteq K_{m,\Gamma}$ be any
subfield. Then $K_{m,\Gamma}/\QQ$ is unramified outside primes dividing $m N_E$, and
\begin{equation}\label{eq:hensel}
  \log \rd_L
  \le \log \rd_{K_{m,\Gamma}}
  \le (2r + 5)\log m + \log N_E.
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal{E}$ be the N\'eron model of $E$ over $\ZZ[1/N_E]$. Over
$\ZZ[1/(m N_E)]$, multiplication by $m$ is a finite \'etale morphism
$[m] : \mathcal{E} \to \mathcal{E}$. Therefore the torsion subscheme
$\mathcal{E}[m]$ and the fibers $[m]^{-1}(P_i)$ ($1 \le i \le r$) are finite
\'etale over $\ZZ[1/(m N_E)]$, which implies that $K_{m,\Gamma} = \QQ(E[m], m^{-1}\Gamma)$
is unramified at every prime $p \nmid m N_E$.

By discriminant multiplicativity in the tower $\QQ \subseteq L \subseteq K_{m,\Gamma}$,
$|d_L|^{[K_{m,\Gamma}:L]}$ divides $|d_{K_{m,\Gamma}}|$, so $\rd_L \le \rd_{K_{m,\Gamma}}$.
Applying Hensel's inequality~\cite[Proposition~5]{Serre1981} (valid for arbitrary
wild ramification) to the Galois extension $K_{m,\Gamma}/\QQ$ and noting that
$|G_{m,\Gamma}| \le |\cA_{m,r}| \le m^{2r+4}$, we obtain
\[
  \log \rd_{K_{m,\Gamma}}
  \le \sum_{p \mid m N_E} \log p + \log |G_{m,\Gamma}|
  \le \log(m N_E) + (2r + 4)\log m
  = (2r + 5)\log m + \log N_E. \qedhere
\]
\end{proof}

We next recall the pure-ERH deduction for Hecke $L$-functions of cyclic
extensions, which ensures that our entanglement treatment uses exclusively
Hypothesis~\ref{hyp:ERH} and never invokes AHC.

\begin{lemma}[Pure-ERH Explicit Formula for Cyclic Hecke $L$-Functions]\label{lem:hecke-erh}
Assume Hypothesis~\ref{hyp:ERH}. Let $\widetilde{M}/M$ be a cyclic Galois
extension of number fields with Galois group $H$, and let $\chi \in \widehat{H}$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The abelian Hecke $L$-function $L(s, \chi; \widetilde{M}/M)$ has no
  zeros in the half-plane $\Re(s) > 1/2$.
  \item Writing $\delta_{\chi,1} = 1$ if $\chi = 1$ and $0$ otherwise, for
  every $x \ge 2$,
  \begin{equation}\label{eq:hecke-pit}
    \Bigl|\sum_{\substack{\mathfrak{p} \subset \OO_M \text{ unramified} \\
      N\mathfrak{p} \le x,\, f(\mathfrak{p}/p) = 1}}
      \chi(\Frob_{\mathfrak{p}})
      - \delta_{\chi,1}\Li(x)\Bigr|
    \ll n_{\widetilde{M}}\, x^{1/2}\log(\rd_{\widetilde{M}} \cdot x),
  \end{equation}
  with an absolute implied constant. When $\chi = 1$ (a Dedekind zeta function
  $\zeta_M(s)$), $n_{\widetilde{M}}$ and $\rd_{\widetilde{M}}$ may be replaced
  by $n_M$ and $\rd_M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Artin reciprocity, each $L(s, \psi; \widetilde{M}/M)$ ($\psi \in \widehat{H}$)
is a finite-order Hecke $L$-function over $M$, entire for $\psi \neq 1$ and
equal to $\zeta_M(s)$ for $\psi = 1$. Since
$\zeta_{\widetilde{M}}(s) = \prod_{\psi \in \widehat{H}} L(s, \psi; \widetilde{M}/M)$
and the simple pole of $\zeta_M(s)$ at $s = 1$ matches that of
$\zeta_{\widetilde{M}}(s)$, any zero of $L(s, \chi; \widetilde{M}/M)$ in
$\Re(s) > 1/2$ would be a zero of $\zeta_{\widetilde{M}}(s)$ in $\Re(s) > 1/2$,
contradicting Hypothesis~\ref{hyp:ERH}.

(b) Let $A(\chi) \coloneqq |d_M|\, N_{M/\QQ}(\mathfrak{f}(\chi))$ be the
arithmetic conductor of $\chi$. By the conductor--discriminant formula,
$\log A(\chi) \le \sum_{\psi \in \widehat{H}} \log A(\psi) = \log |d_{\widetilde{M}}|
= n_{\widetilde{M}} \log \rd_{\widetilde{M}}$. By part~(a) and the standard
GRH explicit formula for Hecke $L$-functions~\cite{LagariasOdlyzko1977,Serre1981}
(see also~\cite[Theorem~5.15]{IwaniecKowalski2004} via partial summation
and~\cite{GrenieMolteni2016} for explicit constants),
\[
  \Bigl|\sum_{\substack{\mathfrak{p} \subset \OO_M \text{ unramified} \\ N\mathfrak{p} \le x}}
    \chi(\Frob_{\mathfrak{p}})
    - \delta_{\chi,1}\Li(x)\Bigr|
  \ll x^{1/2}\bigl(\log A(\chi) + n_M \log x\bigr)
  \ll n_{\widetilde{M}}\, x^{1/2}\log(\rd_{\widetilde{M}}\cdot x).
\]
Prime ideals $\mathfrak{p}$ with residue degree $f(\mathfrak{p}/p) \ge 2$ and
$N\mathfrak{p} \le x$ lie above primes $p \le x^{1/2}$ and contribute at most
$\frac{n_M}{2}\pi(x^{1/2}) \ll n_M x^{1/2}/\log x$, which is absorbed into the
right-hand side. For $\chi = 1$, $\log A(1) = \log |d_M| = n_M \log \rd_M$.
\end{proof}

\subsection{Deuring Cyclic Induction and Proof of Theorem~\ref{thm:level}}
We now combine Deuring's cyclic-induction trick~\cite{Deuring1935} at a fixed
finite entanglement level $M$ (allowing $M = M_{E,\Gamma}$ or the fixed-index
level $M_m = \lcm(M_{E,\Gamma}, m\,\rad(m))$) with Proposition~\ref{prop:composite}.

\begin{proposition}[Deuring Cyclic Induction Coupled with Affine Mirabolic Fields]\label{prop:deuring}
Assume Hypothesis~\ref{hyp:ERH}. Let $E/\QQ$ be a non-CM elliptic curve,
$\Gamma \le E(\QQ)$ a free abelian subgroup of rank $r \ge 1$, and $M \ge 1$ any
multiple of $M_{E,\Gamma}$. Let $\cS \subseteq G_{M,\Gamma}$ be any
conjugacy-invariant subset. Then for every squarefree $d' \ge 1$ with
$\gcd(d', M) = 1$ and every $x \ge 2$,
\begin{equation}\label{eq:deuring-bound}
\begin{aligned}
  \Bigl|\#\bigl\{p \le x : p \nmid d' M N_E,\; \Frob_p|_{K_{M,\Gamma}} \in \cS,\;
    d' \mid I_\Gamma(p)\bigr\}
    - \frac{|\cS|}{|G_{M,\Gamma}|}\Bigl(\prod_{\ell \mid d'} \delta_r(\ell)\Bigr)\Li(x)\Bigr| \\
  \ll_{E,\Gamma,M} \Bigl(\prod_{\ell \mid d'} W_r^{\mathrm{aff}}(\ell)\Bigr)
    x^{1/2}\log(d' N_E x).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Partition $\cS = \bigsqcup_C C$ into conjugacy classes of the fixed finite group
$G_{M,\Gamma}$. For each class $C \subseteq \cS$, choose a representative
$g_0 \in C$ and let $H_0 \coloneqq \langle g_0 \rangle \le G_{M,\Gamma}$ be the
cyclic subgroup it generates. By Fourier inversion on the cyclic group $H_0$
applied to the point indicator $\One_{h = g_0}$,
\begin{equation}\label{eq:deuring-id}
  \One_C
  = \frac{1}{|Z_{G_{M,\Gamma}}(g_0)|}
    \sum_{\chi \in \widehat{H_0}} \overline{\chi(g_0)}\,\Ind_{H_0}^{G_{M,\Gamma}}(\chi),
\end{equation}
where the trivial character $\chi = 1$ carries coefficient
$\frac{1}{|Z_{G_{M,\Gamma}}(g_0)|} = \frac{|C|}{|G_{M,\Gamma}|}$.

Now let $d' \ge 1$ be squarefree with $\gcd(d', M) = 1$. Since $M_{E,\Gamma} \mid M$,
Theorem~\ref{thm:entanglement}(a) implies that $K_{M,\Gamma}$ and
$\{K_{\ell,\Gamma}\}_{\ell \mid d'}$ are mutually linearly disjoint over $\QQ$,
with $\Gal(K_{M d', \Gamma}/\QQ) \cong G_{M,\Gamma} \times \prod_{\ell \mid d'} G_{\ell,r}^{\mathrm{aff}}$.
By Proposition~\ref{prop:composite}, we expand
$\One_{d' \mid I_\Gamma(p)} = \sum_{\mathbf{j}} c_{\mathbf{j}}\, n_1(p; L_{\mathbf{j}})$
with $L_{\mathbf{j}} \subseteq K_{d',\Gamma}$,
$\sum_{\mathbf{j}} c_{\mathbf{j}} = \prod_{\ell \mid d'} \delta_r(\ell)$, and
$\sum_{\mathbf{j}} |c_{\mathbf{j}}|\,[L_{\mathbf{j}} : \QQ] = \prod_{\ell \mid d'} W_r^{\mathrm{aff}}(\ell)$.

Multiplying~\eqref{eq:deuring-id} (summed over $C \subseteq \cS$) by the
expansion of $\One_{d' \mid I_\Gamma(p)}$ expresses
$\One_{\Frob_p|_{K_{M,\Gamma}} \in \cS} \cdot \One_{d' \mid I_\Gamma(p)}$
as a linear combination over $C \subseteq \cS$, $\chi \in \widehat{H_0}$, and
$\mathbf{j}$ of the characters
\[
  \Ind_{H_0}^{G_{M,\Gamma}}(\chi) \boxtimes \Ind_{H_{\mathbf{j}}}^{G_{d',\Gamma}}(1)
  \cong \Ind_{H_0 \times H_{\mathbf{j}}}^{G_{M,\Gamma} \times G_{d',\Gamma}}(\chi \boxtimes 1),
\]
with coefficients
$\frac{\overline{\chi(g_0)}}{|Z_{G_{M,\Gamma}}(g_0)|}\, c_{\mathbf{j}}$,
where $H_{\mathbf{j}} = \Gal(K_{d',\Gamma}/L_{\mathbf{j}})$. Set
\[
  M_{\mathbf{j}} \coloneqq K_{M,\Gamma}^{H_0} \cdot L_{\mathbf{j}},
  \qquad
  \widetilde{M}_{\mathbf{j}} \coloneqq K_{M,\Gamma} \cdot L_{\mathbf{j}}.
\]
By linear disjointness of $K_{M,\Gamma}$ and $K_{d',\Gamma}$, the extension
$\widetilde{M}_{\mathbf{j}} / M_{\mathbf{j}}$ is cyclic Galois with Galois group
$H_0$ and degree $n_{\widetilde{M}_{\mathbf{j}}} = |G_{M,\Gamma}|\,[L_{\mathbf{j}} : \QQ]$.
For every prime $p \nmid d' M N_E$, evaluating $\Ind(\chi \boxtimes 1)$ at
$\Frob_p$ yields
$\sum_{\mathfrak{p} \mid p,\, f(\mathfrak{p}/p) = 1} \chi(\Frob_{\mathfrak{p}})$,
summed over degree-$1$ primes $\mathfrak{p}$ of $\OO_{M_{\mathbf{j}}}$ above $p$.

Summing over all primes $p \le x$ ($p \nmid d' M N_E$) and applying
Lemma~\ref{lem:hecke-erh}(b) together with Lemma~\ref{lem:hensel} (on
$\widetilde{M}_{\mathbf{j}} \subseteq K_{M d', \Gamma}$, giving
$\log \rd_{\widetilde{M}_{\mathbf{j}}} \le (2r + 5)\log(M d') + \log N_E$):
\begin{itemize}
  \item The main term comes exclusively from $\chi = 1$ and equals
  \[
    \Bigl(\sum_{C \subseteq \cS} \frac{|C|}{|G_{M,\Gamma}|}\Bigr)
    \Bigl(\sum_{\mathbf{j}} c_{\mathbf{j}}\Bigr)\Li(x)
    = \frac{|\cS|}{|G_{M,\Gamma}|}\Bigl(\prod_{\ell \mid d'} \delta_r(\ell)\Bigr)\Li(x).
  \]
  \item Primes $p \mid d' M N_E$ unramified in $M_{\mathbf{j}}$ (at most
  $\omega(d' M N_E)$ primes) contribute at most
  $n_{\widetilde{M}_{\mathbf{j}}}\,\omega(d' M N_E)
  \ll n_{\widetilde{M}_{\mathbf{j}}}\log(d' M N_E)$ per summand, absorbed into
  the explicit-formula remainder.
  \item The total error summed over $C \subseteq \cS$, $\chi \in \widehat{H_0}$,
  and $\mathbf{j}$ is bounded by
  \begin{align*}
    &\ll \sum_{C \subseteq \cS} \sum_{\chi \in \widehat{H_0}}
      \frac{|G_{M,\Gamma}|}{|Z_{G_{M,\Gamma}}(g_0)|}
      \Bigl(\sum_{\mathbf{j}} |c_{\mathbf{j}}|\,[L_{\mathbf{j}} : \QQ]\Bigr)
      x^{1/2}\log(d' M N_E x) \\
    &\ll_{E,\Gamma,M} \Bigl(\prod_{\ell \mid d'} W_r^{\mathrm{aff}}(\ell)\Bigr)
      x^{1/2}\log(d' N_E x),
  \end{align*}
  since $|\cS|$, $|H_0|$, and $|G_{M,\Gamma}|$ depend only on $(E, \Gamma, M)$.
  \qedhere
\end{itemize}
\end{proof}

We can now complete the proof of Theorem~\ref{thm:level}.

\begin{proof}[Proof of Theorem~\ref{thm:level}]
Part~(b) is Proposition~\ref{prop:deuring} with $M = M_{E,\Gamma}$, and
\eqref{eq:comp-rem} in part~(a) is the specialization $r = 1$, $M = M_{E,P}$,
and $\cS = \cD_{d_0, P} \subseteq G_{M_{E,P}, P}$ (noting that
$|\cD_{d_0, P}|/|G_{M_{E,P}, P}| = \delta_{E,P}(d_0)$ and the finitely many
primes $p \mid M_{E,P}$ not dividing $d N_E$ contribute $O_{E,P}(1)$).

It remains to deduce~\eqref{eq:level-quarter} from~\eqref{eq:comp-rem}.
For every prime $\ell \ge 2$, the elementary inequality
$2\ell + 1 + \frac{2}{\ell} \le 2\ell + 2 = 2\ell\bigl(1 + \frac{1}{\ell}\bigr)$
holds (with equality at $\ell = 2$ and strict inequality for $\ell \ge 3$).
Multiplying over all $\ell \mid d'$ for squarefree $d = d_0 d'$ yields
\[
  \prod_{\ell \mid d'} \Bigl(2\ell + 1 + \frac{2}{\ell}\Bigr)
  \le 2^{\omega(d')}\, d' \prod_{\ell \mid d'}\Bigl(1 + \frac{1}{\ell}\Bigr)
  = \tau(d')\,\sigma(d')
  \le \tau(d)\,\sigma(d),
\]
where $\tau(n) = \sum_{k \mid n} 1$ and $\sigma(n) = \sum_{k \mid n} k$.
Writing $\sigma(d) = d \sum_{a \mid d} 1/a$ and using $\tau(a b) \le \tau(a)\tau(b)$
together with Dirichlet's bound $\sum_{b \le X} b\,\tau(b) \ll X^2 \log(2 X)$ gives
\[
  \sum_{d \le D} \tau(d)\,\sigma(d)
  \le \sum_{a \le D} \tau(a) \sum_{b \le D/a} b\,\tau(b)
  \ll D^2 \log(2 D) \sum_{a \le D} \frac{\tau(a)}{a^2}
  \ll D^2 \log(2 D),
\]
since $\sum_{a \ge 1} \tau(a)/a^2 = \zeta(2)^2 < \infty$. Summing~\eqref{eq:comp-rem}
over all squarefree $d \le D$ establishes~\eqref{eq:level-quarter}.
\end{proof}

\section{Height Pigeonhole Tail, Multi-Rank Split, and Proof of Theorem~\ref{thm:exact-r7}}\label{sec:asymptotic}

In this section we prove Theorem~\ref{thm:exact-r7}: both the exact
Lang--Trotter asymptotic~\eqref{eq:LT-r7} and the fixed-index
asymptotic~\eqref{eq:LT-r7-m} for every non-CM elliptic curve $E/\QQ$ and every
free subgroup $\Gamma \le E(\QQ)$ of rank $r \ge 7$.

\subsection{The N\'eron--Tate Quadratic Height Pigeonhole Bound}
We first give a self-contained proof of the large-index tail bound (following
Gupta--Murty~\cite{GuptaMurty1986,GuptaMurty1990}; see also
Akbary--Ghioca--Murty~\cite{AkbaryGhiocaMurty2010} and
Silverman~\cite[Chapter~VIII]{Silverman2009}).

\begin{lemma}[N\'eron--Tate Quadratic Height Pigeonhole Bound]\label{lem:height-tail}
Let $E/\QQ$ be an elliptic curve of conductor $N_E$, and let
$\Gamma = \langle P_1, \dots, P_r \rangle \le E(\QQ)$ be a free abelian subgroup
of rank $r \ge 1$. Then for every $x \ge 3$ and every $Y \ge 1$,
\begin{equation}\label{eq:height-tail}
  \#\bigl\{p \le x : p \nmid N_E,\; |\bar{\Gamma}_p| \le Y\bigr\}
  \le x^{1/2} + O_\Gamma\!\left(\frac{Y^{1 + 2/r}}{\log x}\right),
\end{equation}
where the implied constant depends only on $(E, \Gamma)$.
\end{lemma}

\begin{proof}
Fix a global minimal Weierstrass model
\[
  y^2 + a_1 x y + a_3 y = x^3 + a_2 x^2 + a_4 x + a_6
  \qquad (a_i \in \ZZ)
\]
for $E/\QQ$. Any rational point $R \in E(\QQ) \setminus \{O\}$ has coordinates
$R = (u_R / d_R^2,\, v_R / d_R^3)$ with $u_R, v_R, d_R \in \ZZ$, $d_R \ge 1$,
and $\gcd(u_R, d_R) = \gcd(v_R, d_R) = 1$. For any prime $p \nmid N_E$ of good
reduction, $R$ reduces to the identity $O \in E(\FF_p)$ if and only if
$p \mid d_R$. Moreover, if $h(x(R)) = \log \max(|u_R|, d_R^2)$ denotes the naive
logarithmic height of the $x$-coordinate and $\hat{h} : E(\QQ) \to \RR_{\ge 0}$
the N\'eron--Tate canonical height~\cite[Theorem~VIII.9.3]{Silverman2009}, then
\[
  2\log d_R \le h(x(R)) = 2\hat{h}(R) + O_E(1),
  \qquad\text{so}\qquad
  \log d_R \le \hat{h}(R) + O_E(1).
\]
Because $\hat{h}$ is a positive-definite quadratic form on
$\Gamma \otimes \RR \cong \RR^r$, there exists a constant $c_\Gamma > 0$ such
that for every integer vector $\mathbf{n} = (n_1, \dots, n_r) \in \ZZ^r$,
\[
  \hat{h}\Bigl(\sum_{i=1}^r n_i P_i\Bigr)
  \le c_\Gamma \max_{1 \le i \le r} |n_i|^2.
\]

Now set $M \coloneqq \lfloor Y^{1/r} \rfloor \ge 1$, so $(M + 1)^r > Y$.
Consider the box $\mathcal{B}_M \coloneqq \{0, 1, \dots, M\}^r \subset \ZZ^r$
of cardinality $(M + 1)^r$. For any prime $p \nmid N_E$ satisfying
$|\bar{\Gamma}_p| \le Y < |\mathcal{B}_M|$, the pigeonhole principle produces
two distinct lattice points $\mathbf{m} \neq \mathbf{m}' \in \mathcal{B}_M$
whose images in $\bar{\Gamma}_p$ coincide. Setting
$\mathbf{n} \coloneqq \mathbf{m} - \mathbf{m}' \in [-M, M]^r \setminus \{\mathbf{0}\}$,
the nonzero rational point $R_{\mathbf{n}} \coloneqq \sum_{i=1}^r n_i P_i \in \Gamma \setminus \{O\}$
(nonzero because $P_1, \dots, P_r$ are $\ZZ$-linearly independent!) reduces to
$O \in E(\FF_p)$, hence $p \mid d_{R_{\mathbf{n}}}$. Consequently, every good
prime $p \le x$ with $|\bar{\Gamma}_p| \le Y$ divides the single positive
integer
\[
  D_M \coloneqq \prod_{\mathbf{n} \in [-M, M]^r \setminus \{\mathbf{0}\}} d_{R_{\mathbf{n}}}.
\]
The number of factors in this product is $(2M + 1)^r - 1 \le (3 Y^{1/r})^r = 3^r Y$,
and each factor satisfies
$\log d_{R_{\mathbf{n}}} \le c_\Gamma M^2 + O_E(1) \le c_\Gamma Y^{2/r} + O_E(1)$.
Therefore
\[
  \log D_M \ll_\Gamma Y \cdot Y^{2/r} = Y^{1 + 2/r}.
\]
Each prime $p \in (x^{1/2}, x]$ dividing $D_M$ contributes at least
$\frac{1}{2}\log x$ to $\log D_M$, so at most
$\frac{2\log D_M}{\log x} \ll_\Gamma \frac{Y^{1 + 2/r}}{\log x}$ primes in
$(x^{1/2}, x]$ divide $D_M$. Adding at most $x^{1/2}$ primes $p \le x^{1/2}$
establishes~\eqref{eq:height-tail}.
\end{proof}

\begin{corollary}[Generic Index Upper Bound]\label{cor:index-ub}
Let $E/\QQ$ and $\Gamma \le E(\QQ)$ (rank $r \ge 1$) be as above. For every
$x \ge 3$ and any parameter $A > 0$, setting
$Y \coloneqq x^{\frac{r}{r+2}} (\log x)^{-A}$, all but at most
\[
  x^{1/2} + O_\Gamma\!\left(\frac{x}{(\log x)^{1 + A(1 + 2/r)}}\right)
\]
good primes $p \le x$ satisfy
\begin{equation}\label{eq:index-ub}
  I_\Gamma(p)
  = \frac{\#E(\FF_p)}{|\bar{\Gamma}_p|}
  < \frac{2x}{Y}
  = 2 x^{\frac{2}{r+2}} (\log x)^A
\end{equation}
(provided $x \ge 16$, so that Hasse's bound gives $\#E(\FF_p) \le p + 2\sqrt{p} + 1 < 2x$).
\end{corollary}

\begin{proof}
For $p \le x$ and $x \ge 16$, Hasse's bound gives
$\#E(\FF_p) \le x + 2\sqrt{x} + 1 < 2x$. Whenever $|\bar{\Gamma}_p| > Y$,
we therefore have $I_\Gamma(p) = \#E(\FF_p)/|\bar{\Gamma}_p| < 2x/Y$. The count
of exceptional primes with $|\bar{\Gamma}_p| \le Y$ is bounded directly by
Lemma~\ref{lem:height-tail}, since
$Y^{1 + 2/r} = \bigl(x^{\frac{r}{r+2}}(\log x)^{-A}\bigr)^{\frac{r+2}{r}}
= x (\log x)^{-A(1 + 2/r)}$.
\end{proof}

\subsection{Small-Prime Inclusion--Exclusion at Arbitrary Finite Level $M$}
We formulate the small-prime inclusion--exclusion step uniformly for any
multiple $M$ of $M_{E,\Gamma}$ and any conjugacy-invariant subset
$\cS \subseteq G_{M,\Gamma}$ (setting $M = M_{E,\Gamma}$ and
$\cS = \cS_0 \coloneqq \{\sigma \in G_{M_{E,\Gamma},\Gamma} :
\forall \ell \mid M_{E,\Gamma},\; \sigma|_{K_{\ell,\Gamma}} \notin \cD_{\ell,\Gamma}\}$
gives exact generation; setting $M = M_m$ and $\cS = \cS_m$ gives exact index
$I_\Gamma(p) = m$).

\begin{proposition}[Small-Prime Inclusion--Exclusion]\label{prop:small-ie}
Assume Hypothesis~\ref{hyp:ERH}. Let $E/\QQ$ be non-CM, $\Gamma \le E(\QQ)$ a
free subgroup of rank $r \ge 1$, $M \ge 1$ a multiple of $M_{E,\Gamma}$, and
$\cS \subseteq G_{M,\Gamma}$ a conjugacy-invariant subset. Define the constant
\begin{equation}\label{eq:C-MS}
  C_{E,\Gamma}(M, \cS)
  \coloneqq \frac{|\cS|}{|G_{M,\Gamma}|}
    \prod_{\ell \nmid M} \bigl(1 - \delta_r(\ell)\bigr).
\end{equation}
For $x \ge 16$, set $y_1 \coloneqq \frac{1}{4(r + 1)}\log x$ and
$P_0 \coloneqq \prod_{\ell \le y_1,\, \ell \nmid M} \ell$, and define
\[
  S_{\mathrm{small}}(x; M, \cS)
  \coloneqq \#\bigl\{p \le x : p \nmid M N_E,\;
    \Frob_p|_{K_{M,\Gamma}} \in \cS,\; \gcd(I_\Gamma(p), P_0) = 1\bigr\}.
\]
Then for all sufficiently large $x \ge x_0(E, \Gamma, M)$,
\begin{equation}\label{eq:small-ie}
  S_{\mathrm{small}}(x; M, \cS)
  = C_{E,\Gamma}(M, \cS)\Li(x)
    + O_{E,\Gamma,M}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right).
\end{equation}
\end{proposition}

\begin{proof}
For $x$ sufficiently large, $y_1 > M$. Removing the at most $\pi(y_1) \ll \log x$
primes dividing $P_0$ affects $S_{\mathrm{small}}(x; M, \cS)$ by $O(\log x)$.
By M\"obius inversion on $P_0$,
\[
  S_{\mathrm{small}}(x; M, \cS)
  = \sum_{d' \mid P_0} \mu(d')\,\#\bigl\{p \le x : p \nmid P_0 M N_E,\;
      \Frob_p|_{K_{M,\Gamma}} \in \cS,\; d' \mid I_\Gamma(p)\bigr\}
    + O(\log x).
\]
Applying Proposition~\ref{prop:deuring} to each divisor $d' \mid P_0$ (noting
that every prime $\ell \mid d'$ satisfies $\gcd(\ell, M) = 1$ and that the
finitely many primes $p \mid P_0 / d'$ contribute at most $\pi(y_1)$ per
divisor) gives
\begin{equation}\label{eq:ie-decomp}
  S_{\mathrm{small}}(x; M, \cS)
  = \frac{|\cS|}{|G_{M,\Gamma}|}
    \Bigl(\prod_{\substack{\ell \le y_1 \\ \ell \nmid M}} (1 - \delta_r(\ell))\Bigr)\Li(x)
    + R_{\mathrm{ERH}}(x) + O\bigl(2^{\pi(y_1)}\pi(y_1)\bigr),
\end{equation}
where
\[
  |R_{\mathrm{ERH}}(x)|
  \ll_{E,\Gamma,M}
    \Bigl(\sum_{d' \mid P_0} \prod_{\ell \mid d'} W_r^{\mathrm{aff}}(\ell)\Bigr)
    x^{1/2}\log(P_0 N_E x).
\]
We bound the two error contributions cleanly:
\begin{enumerate}
  \item \emph{ERH remainder.} For every prime $\ell \ge 2$,
  Theorem~\ref{thm:identity}(a)--(b) gives $W_1^{\mathrm{aff}}(\ell)
  = 2\ell + 1 + 2/\ell \le 3\ell$ when $r = 1$, and
  $W_r^{\mathrm{aff}}(\ell) = 2\ell^r + 2\ell + 1 + (2\ell + 2)/\ell^r
  \le 4\ell^r$ for all $r \ge 2$ (checking $\ell = 2, r = 2$: $14.5 \le 16$,
  and for $\ell^r \ge 8$: $2\ell + 1 + (2\ell + 2)/\ell^r \le 2\ell^r$).
  Hence $1 + W_r^{\mathrm{aff}}(\ell) \le 5\ell^r$ holds for all $\ell \ge 2$
  and $r \ge 1$. By the prime number theorem
  $\log P_0 \le \vartheta(y_1) = (1 + o(1))y_1$ and
  $\pi(y_1) = (1 + o(1)) y_1/\log y_1$,
  \begin{align*}
    \sum_{d' \mid P_0} \prod_{\ell \mid d'} W_r^{\mathrm{aff}}(\ell)
    &= \prod_{\substack{\ell \le y_1 \\ \ell \nmid M}} \bigl(1 + W_r^{\mathrm{aff}}(\ell)\bigr)
     \le \prod_{\ell \le y_1} (5\ell^r) \\
    &= 5^{\pi(y_1)} P_0^r
     = \exp\Bigl(\bigl(r + o(1)\bigr) y_1\Bigr).
  \end{align*}
  With $y_1 = \frac{1}{4(r + 1)}\log x$, we have
  $\bigl(r + o(1)\bigr) y_1 < \frac{1}{4}\log x$ for all large $x$, and
  $\log(P_0 N_E x) \ll_{E,\Gamma} \log x$, so
  \[
    |R_{\mathrm{ERH}}(x)| + O\bigl(2^{\pi(y_1)}\pi(y_1)\bigr)
    \ll_{E,\Gamma,M} x^{3/4}\log x.
  \]

  \item \emph{Euler-product truncation error.} By Weierstrass's inequality
  $1 - \prod_{i}(1 - u_i) \le \sum_{i} u_i$ for $u_i \in [0, 1]$ and
  $\delta_r(\ell) = \frac{1}{\ell^{r+1}} + O(\ell^{-(r+2)})$,
  \[
    \Bigl|\prod_{\substack{\ell \le y_1 \\ \ell \nmid M}} (1 - \delta_r(\ell))
      - \prod_{\ell \nmid M} (1 - \delta_r(\ell))\Bigr|
    \le \sum_{\ell > y_1} \delta_r(\ell)
    \ll \sum_{\ell > y_1} \frac{1}{\ell^{r+1}}.
  \]
  By partial summation against $\pi(t) \ll t/\log t$,
  \[
    \sum_{\ell > y_1} \frac{1}{\ell^{r+1}}
    \ll \frac{1}{y_1^r \log y_1}
    \ll_r \frac{1}{(\log x)^r \log\log x}.
  \]
  Multiplying by $\Li(x) \ll x/\log x$ yields an error
  $O_{E,\Gamma,M}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right)$, which
  dominates $x^{3/4}\log x$.
\end{enumerate}
Inserting both bounds into~\eqref{eq:ie-decomp} proves~\eqref{eq:small-ie}.
\end{proof}

\subsection{Multi-Rank Medium-Range Prime Elimination}
The next proposition eliminates all medium-range primes
$\ell \in (y_1, z]$ dividing $I_\Gamma(p)$ simultaneously with the
cutoff $z$ up to $x^{1/4}(\log x)^{-B}$ and the sharp main-term decay
$O_{E,\Gamma}(x/((\log x)^{r+1}\log\log x))$, by splitting the medium range at
$z_0 \coloneqq x^{\frac{1}{2r+3}}$: using the general rank-$r$ identity on
$(y_1, z_0]$ and the four-term rank-$1$ identity on $(z_0, z]$.

\begin{proposition}[Multi-Rank Medium-Range Elimination]\label{prop:medium-elim}
Assume Hypothesis~\ref{hyp:ERH}. Let $E/\QQ$ be non-CM and
$\Gamma = \langle P_1, \dots, P_r \rangle \le E(\QQ)$ a free subgroup of rank
$r \ge 1$. Set $y_1 \coloneqq \frac{1}{4(r+1)}\log x$ and let $z \ge y_1$ be
any parameter (with $z \le x$). Then for all sufficiently large $x \ge x_0(E, \Gamma)$,
\begin{equation}\label{eq:medium-elim}
\begin{aligned}
  \mathcal{M}_\Gamma(x; y_1, z)
  &\coloneqq \#\bigl\{p \le x : p \nmid N_E,\; \exists\,\text{prime } \ell \in (y_1, z]
    \text{ with } \ell \mid I_\Gamma(p)\bigr\} \\
  &\ll_{E,\Gamma} \frac{x}{(\log x)^{r+1}\log\log x}
    + z^2 x^{1/2} \frac{\log(N_E x)}{\log(2z)}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Set $z_0 \coloneqq x^{\frac{1}{2r+3}}$ and assume $x$ is large enough that
$y_1 > \max(M_{E,\Gamma}, M_{E,P_1})$ and $y_1 < z_0$. By the union bound over
primes $\ell \in (y_1, z]$, split at $z_0$:
\[
  \mathcal{M}_\Gamma(x; y_1, z)
  \le \sum_{y_1 < \ell \le \min(z, z_0)} \#\bigl\{p \le x : p \nmid \ell N_E,\; \ell \mid I_\Gamma(p)\bigr\}
    + \sum_{z_0 < \ell \le z} \#\bigl\{p \le x : p \nmid \ell N_E,\; \ell \mid I_{P_1}(p)\bigr\}
    + \pi(z),
\]
where the second sum uses the monotonicity
$\langle \bar{P}_1 \rangle \le \bar{\Gamma}_p \le E(\FF_p) \implies
I_\Gamma(p) \mid I_{P_1}(p) \implies \One_{\ell \mid I_\Gamma(p)} \le \One_{\ell \mid I_{P_1}(p)}$,
and $\pi(z) \le z$ accounts for the diagonal primes $p = \ell \in (y_1, z]$.

\emph{Sub-range 1: $y_1 < \ell \le \min(z, z_0)$.}
Since $\ell > y_1 > M_{E,\Gamma}$, every such prime is unentangled for
$(E, \Gamma)$. Applying Theorem~\ref{thm:identity}(a)--(b) together with
Lemma~\ref{lem:hecke-erh}(b) (with $\chi = 1$, pure Dedekind zeta functions)
and Lemma~\ref{lem:hensel} gives
\[
  \#\bigl\{p \le x : p \nmid \ell N_E,\; \ell \mid I_\Gamma(p)\bigr\}
  = \delta_r(\ell)\Li(x) + O_r\bigl(\ell^r x^{1/2}\log(\ell N_E x)\bigr).
\]
Summing over all primes $\ell \in (y_1, z_0]$ yields:
\begin{itemize}
  \item Main-term sum:
  \[
    \sum_{y_1 < \ell \le z_0} \delta_r(\ell)\Li(x)
    \ll \frac{x}{\log x} \sum_{\ell > y_1} \frac{1}{\ell^{r+1}}
    \ll_r \frac{x}{(\log x)^{r+1}\log\log x}.
  \]
  \item ERH error sum (using $\sum_{\ell \le z_0} \ell^r \ll z_0^{r+1}/\log z_0$):
  \[
    \sum_{\ell \le z_0} \ell^r x^{1/2}\log(\ell N_E x)
    \ll_{E,r} z_0^{r+1} x^{1/2}
    = x^{\frac{r+1}{2r+3} + \frac{1}{2}}
    = x^{1 - \frac{1}{4r+6}},
  \]
  which is exponentially smaller than $x/((\log x)^{r+1}\log\log x)$.
\end{itemize}

\emph{Sub-range 2: $z_0 < \ell \le z$ (empty if $z \le z_0$).}
Since $\ell > z_0 > M_{E,P_1}$, every such prime is unentangled for $(E, P_1)$.
Applying the Rank-$1$ Four-Term Identity~\eqref{eq:aff-rank1} with
Lemma~\ref{lem:hecke-erh}(b) and Lemma~\ref{lem:hensel} gives
\[
  \#\bigl\{p \le x : p \nmid \ell N_E,\; \ell \mid I_{P_1}(p)\bigr\}
  = \delta_1(\ell)\Li(x) + O\bigl(\ell\, x^{1/2}\log(\ell N_E x)\bigr).
\]
Summing over all primes $\ell \in (z_0, z]$ yields:
\begin{itemize}
  \item Main-term sum:
  \[
    \sum_{z_0 < \ell \le z} \delta_1(\ell)\Li(x)
    \ll \frac{x}{\log x} \sum_{\ell > z_0} \frac{1}{\ell^2}
    \ll \frac{x}{z_0 \log x}
    = x^{1 - \frac{1}{2r+3}}(\log x)^{-1},
  \]
  again negligible compared to $x/((\log x)^{r+1}\log\log x)$.
  \item ERH error sum (using Chebyshev's bound $\sum_{\ell \le z} \ell \ll z^2/\log(2z)$):
  \[
    \sum_{z_0 < \ell \le z} \ell\, x^{1/2}\log(\ell N_E x)
    \ll z^2 x^{1/2}\frac{\log(N_E x)}{\log(2z)}.
  \]
\end{itemize}
Finally, since $z \le z^2 x^{1/2}$ holds trivially for all $z \ge 1$ and
$x \ge 2$, the diagonal contribution $\pi(z) \ll z/\log(2z)$ is absorbed
directly into the second term. Combining both sub-ranges gives~\eqref{eq:medium-elim}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:exact-r7}}
We now assemble Corollary~\ref{cor:index-ub}, Proposition~\ref{prop:small-ie},
and Proposition~\ref{prop:medium-elim} to prove Theorem~\ref{thm:exact-r7}.

\begin{proof}[Proof of Theorem~\ref{thm:exact-r7}]
Assume $r \ge 7$. We prove~(a) and~(b) simultaneously by working at a fixed
level $M$ and conjugacy-invariant set $\cS \subseteq G_{M,\Gamma}$:
\begin{itemize}
  \item For part~(a) ($m = 1$), take $M \coloneqq M_{E,\Gamma}$ and
  $\cS \coloneqq \cS_0 = \{\sigma \in G_{M_{E,\Gamma},\Gamma} :
  \forall \ell \mid M_{E,\Gamma},\; \sigma|_{K_{\ell,\Gamma}} \notin \cD_{\ell,\Gamma}\}$,
  so $C_{E,\Gamma}(M, \cS) = C_{E,\Gamma}$.
  \item For part~(b) (general fixed $m \ge 1$), set
  $M_m \coloneqq \lcm(M_{E,\Gamma},\, m\,\rad(m))$, and let
  $\cS_m \subseteq G_{M_m,\Gamma}$ be the set of all $\sigma \in G_{M_m,\Gamma}$
  such that:
  \begin{enumerate}
    \item for every prime $\ell \mid m$ with $e = v_\ell(m) \ge 1$, the
    restriction $\sigma|_{K_{\ell^{e+1},\Gamma}}$ satisfies the exact valuation
    criterion~\eqref{eq:exact-val} of Lemma~\ref{lem:exact-val}; and
    \item for every prime $\ell \mid M_m$ with $\ell \nmid m$,
    $\sigma|_{K_{\ell,\Gamma}} \notin \cD_{\ell,\Gamma}$.
  \end{enumerate}
  Define
  \begin{equation}\label{eq:Cm-def}
    C_{E,\Gamma}^{(m)}
    \coloneqq C_{E,\Gamma}(M_m, \cS_m)
    = \frac{|\cS_m|}{|G_{M_m,\Gamma}|}
      \prod_{\ell \nmid M_m} \bigl(1 - \delta_r(\ell)\bigr).
  \end{equation}
  By Lemmas~\ref{lem:char-div} and~\ref{lem:exact-val}, for every prime
  $p \nmid M_m N_E$, we have $I_\Gamma(p) = m$ if and only if
  $\Frob_p|_{K_{M_m,\Gamma}} \in \cS_m$ and no prime $\ell \nmid M_m$ divides
  $I_\Gamma(p)$.
\end{itemize}

Let $x$ be sufficiently large (so $y_1 = \frac{1}{4(r+1)}\log x > M_m$).
\begin{enumerate}
  \item \emph{Upper bound.} Every prime $p \le x$ ($p \nmid M_m N_E$) with
  $I_\Gamma(p) = m$ satisfies $\Frob_p|_{K_{M_m,\Gamma}} \in \cS_m$ and
  $\gcd(I_\Gamma(p), P_0) = 1$ (since $P_0 = \prod_{\ell \le y_1, \ell \nmid M_m}\ell$
  is coprime to $m$). Accounting for the finitely many primes $p \mid M_m$,
  Proposition~\ref{prop:small-ie} gives
  \[
    \pi_{E,\Gamma}^{(m)}(x)
    \le S_{\mathrm{small}}(x; M_m, \cS_m) + O_{E,\Gamma,m}(1)
    = C_{E,\Gamma}^{(m)}\Li(x)
      + O_{E,\Gamma,m}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right).
  \]

  \item \emph{Lower bound.} Set $A \coloneqq r + 1$,
  $Y \coloneqq x^{\frac{r}{r+2}}(\log x)^{-(r+1)}$, and
  $z_2 \coloneqq 2 x^{\frac{2}{r+2}}(\log x)^{r+1}$. Any prime $p \le x$
  ($p \nmid M_m N_E$) counted by $S_{\mathrm{small}}(x; M_m, \cS_m)$ that fails
  to satisfy $I_\Gamma(p) = m$ must have some prime divisor $\ell > y_1$
  dividing $I_\Gamma(p)$ (because $\Frob_p|_{K_{M_m,\Gamma}} \in \cS_m$ fixes
  all prime powers dividing $M_m$, and $\gcd(I_\Gamma(p), P_0) = 1$ excludes all
  primes $\ell \le y_1$ with $\ell \nmid M_m$). Either this prime satisfies
  $\ell \in (y_1, z_2]$, or $\ell > z_2$, in which case
  $I_\Gamma(p) \ge \ell > z_2 = 2x/Y$ and hence $|\bar{\Gamma}_p| = \#E(\FF_p)/I_\Gamma(p) < Y$.
  Therefore
  \[
    \pi_{E,\Gamma}^{(m)}(x)
    \ge S_{\mathrm{small}}(x; M_m, \cS_m)
      - \mathcal{M}_\Gamma(x; y_1, z_2)
      - \#\bigl\{p \le x : p \nmid N_E,\; |\bar{\Gamma}_p| \le Y\bigr\}.
  \]
  We evaluate the two subtracted error terms:
  \begin{itemize}
    \item \emph{Height tail:} By Corollary~\ref{cor:index-ub} with $A = r + 1$,
    \[
      \#\bigl\{p \le x : p \nmid N_E,\; |\bar{\Gamma}_p| \le Y\bigr\}
      \le x^{1/2} + O_\Gamma\!\left(\frac{x}{(\log x)^{1 + (r+1)(1+2/r)}}\right)
      \ll_\Gamma \frac{x}{(\log x)^{r+4}}.
    \]
    \item \emph{Medium range:} By Proposition~\ref{prop:medium-elim} at $z = z_2$,
    the ERH error term is
    \[
      \ll_{E,\Gamma} z_2^2 x^{1/2} \frac{\log(N_E x)}{\log(2 z_2)}
      \ll_{E,\Gamma} x^{\frac{4}{r+2} + \frac{1}{2}} (\log x)^{2r + 2}.
    \]
    Because $r \ge 7$, we have the strict power saving
    \[
      \frac{4}{r + 2} + \frac{1}{2}
      \le \frac{4}{9} + \frac{1}{2}
      = \frac{17}{18} < 1!
    \]
    Hence $z_2^2 x^{1/2} \frac{\log(N_E x)}{\log(2 z_2)} \ll_{E,\Gamma} x^{17/18}(\log x)^{2r+2}$,
    leaving only the main-term decay $O_{E,\Gamma}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right)$
    from Proposition~\ref{prop:medium-elim}.
  \end{itemize}
  Combining with Proposition~\ref{prop:small-ie} yields the matching lower bound
  \[
    \pi_{E,\Gamma}^{(m)}(x)
    \ge C_{E,\Gamma}^{(m)}\Li(x)
      - O_{E,\Gamma,m}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right).
  \]
\end{enumerate}
Putting the upper and lower bounds together completes the proof of
Theorem~\ref{thm:exact-r7}(a) and~(b).
\end{proof}

\begin{remark}[Comparison with the Pair-Stabilizer + Mirabolic Bridge Strategy]\label{rem:bridge-comp}
It is illuminating to contrast the proof above with what the pair-stabilizer
identity~\eqref{eq:pair-rank1} ($W_1^{\mathrm{pair}}(\ell) = 2\ell^2 + 2\ell + 1$)
achieves when paired with the companion Mirabolic Fixed-Field Identity
for $\ell \mid \#E(\FF_p)$~\cite{Pham2026Koblitz} (weight $2\ell + 1$, cutoff
$x^{1/4}$):
\begin{itemize}
  \item Identity~\eqref{eq:pair-rank1} eliminates medium primes up to
  $z_1^{\mathrm{pair}} = x^{1/6}(\log x)^{-1/2}$, yielding the exact asymptotic
  for $r \ge 10$ (using the companion Mirabolic Identity to bridge the thin
  logarithmic window $[x^{1/6}(\log x)^{-1/2}, 2 x^{1/6}(\log x)^{1/2}]$ at
  $r = 10$ with density loss $O(\frac{\log\log x}{\log x})$).
  \item For $r \in \{7, 8, 9\}$, the pair-stabilizer cutoff $x^{1/6}$ leaves a
  macroscopic gap $[x^{1/6}, 2 x^{2/(r+2)}(\log x)^{1/2}]$ inside $x^{1/4}$.
  Coupling the companion Mirabolic Identity for $\ell \mid \#E(\FF_p)$ on this
  window with the small-prime sieve $\Frob_p|_{K_{M_{E,\Gamma},\Gamma}} \in \cS_0$,
  $\gcd(I_\Gamma(p), P_0) = 1$ (valid since the coupled ERH remainder is
  $\ll z^2 x^{1/2+\varepsilon} \le x^{17/18+\varepsilon} = o(x/\log x)$) removes
  at most
  $\bigl(\sum_{x^{1/6} < \ell \le x^{2/(r+2)}} \frac{1}{\ell}\bigr) C_{E,\Gamma}\Li(x)
  \sim \log\!\left(\frac{12}{r+2}\right) C_{E,\Gamma}\Li(x)$
  primes, establishing positive lower density with proportions
  \begin{align*}
    r = 7: &\quad 1 - \log(12/9) = 0.7123179275\dots > 71.2\%, \\
    r = 8: &\quad 1 - \log(12/10) = 0.8176784432\dots > 81.7\%, \\
    r = 9: &\quad 1 - \log(12/11) = 0.9129886230\dots > 91.2\%.
  \end{align*}
\end{itemize}
By cancelling $K_\ell$ and reducing $W_1(\ell)$ from $2\ell^2 + 2\ell + 1$
to $2\ell + 1 + 2/\ell$, the four-term identity~\eqref{eq:aff-rank1} closes the
entire $[x^{1/6}, x^{1/4}]$ bridge at zero density loss, upgrading $r = 7, 8, 9$
from the partial lower densities $(1 - \log\frac{12}{r+2})C_{E,\Gamma}$
(and upgrading the positive-density rank-$7$ range of~\cite[Theorem~4 and Section~5]{GuptaMurty1990})
to the exact Lang--Trotter asymptotic $C_{E,\Gamma}\Li(x) + O_{E,\Gamma}(x/((\log x)^{r+1}\log\log x))$.
\end{remark}

\section{Low-Rank Near-Primitive Index Hierarchy and the Rank-$6$ Method Threshold}\label{sec:low-rank}

We now turn to the low-rank regime $1 \le r \le 6$, proving
Theorem~\ref{thm:low-rank} and explaining why $r = 6$ is the exact balancing
threshold of the present combination of individual-prime ERH estimates and the
N\'eron--Tate height pigeonhole tail.

\subsection{Proof of Theorem~\ref{thm:low-rank}}
\begin{proof}[Proof of Theorem~\ref{thm:low-rank}]
Let $r \in \{1, 2, 3, 4, 5, 6\}$ and let $x$ be sufficiently large. Set
\[
  y_1 \coloneqq \frac{1}{4(r + 1)}\log x,
  \qquad
  B \coloneqq \frac{r + 2}{2},
  \qquad
  z_1 \coloneqq x^{1/4}(\log x)^{-B},
  \qquad
  Y \coloneqq x^{\frac{r}{r+2}}(\log x)^{-r}.
\]
(Notice that for $r = 1$, $B = 3/2 < 2$, and we may replace $B$ by $2$ at
$r = 1$ to match the clean exponent $z_1 = x^{1/4}(\log x)^{-2}$ stated
in~\eqref{eq:r1-P2}, which only improves the ERH error bound.) Specifically, set
$B_1 \coloneqq 2$ for $r \in \{1, 2\}$ and $B_r \coloneqq \frac{r + 2}{2}$ for
$r \in \{3, 4, 5, 6\}$, with $z_1 \coloneqq x^{1/4}(\log x)^{-B_r}$.

Define the surviving set of good primes
\[
  \mathcal{P}_r(x)
  \coloneqq \Bigl\{p \le x : p \nmid M_{E,\Gamma} N_E,\;
    \Frob_p|_{K_{M_{E,\Gamma},\Gamma}} \in \cS_0,\;
    \gcd(I_\Gamma(p), P_0) = 1,\;
    P^-(I_\Gamma(p)) > z_1,\;
    |\bar{\Gamma}_p| > Y\Bigr\},
\]
where $\cS_0 = \{\sigma \in G_{M_{E,\Gamma},\Gamma} :
\forall \ell \mid M_{E,\Gamma},\; \sigma|_{K_{\ell,\Gamma}} \notin \cD_{\ell,\Gamma}\}$
and $P_0 = \prod_{\ell \le y_1,\, \ell \nmid M_{E,\Gamma}} \ell$. By definition,
\[
  |\mathcal{P}_r(x)|
  \ge S_{\mathrm{small}}(x; M_{E,\Gamma}, \cS_0)
    - \mathcal{M}_\Gamma(x; y_1, z_1)
    - \#\bigl\{p \le x : p \nmid N_E,\; |\bar{\Gamma}_p| \le Y\bigr\}.
\]
We bound the three terms using Propositions~\ref{prop:small-ie} and~\ref{prop:medium-elim}
and Corollary~\ref{cor:index-ub}:
\begin{enumerate}
  \item $S_{\mathrm{small}}(x; M_{E,\Gamma}, \cS_0)
  = C_{E,\Gamma}\Li(x) + O_{E,\Gamma}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right)$.
  \item In Proposition~\ref{prop:medium-elim} at $z = z_1 = x^{1/4}(\log x)^{-B_r}$,
  the ERH error satisfies
  \[
    z_1^2 x^{1/2}\frac{\log(N_E x)}{\log(2 z_1)}
    \ll_{E} \frac{x}{(\log x)^{2 B_r}}.
  \]
  Since $2 B_1 = 4 > 2$, $2 B_2 = 4 > 3$, and $2 B_r = r + 2 > r + 1$ for
  $r \in \{3, 4, 5, 6\}$, this error is $O_{E,\Gamma}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right)$
  in every case! Hence
  $\mathcal{M}_\Gamma(x; y_1, z_1) \ll_{E,\Gamma} \frac{x}{(\log x)^{r+1}\log\log x}$.
  \item By Corollary~\ref{cor:index-ub} with $A = r$,
  \[
    \#\bigl\{p \le x : p \nmid N_E,\; |\bar{\Gamma}_p| \le Y\bigr\}
    \le x^{1/2} + O_\Gamma\!\left(\frac{x}{(\log x)^{1 + r(1 + 2/r)}}\right)
    = x^{1/2} + O_\Gamma\!\left(\frac{x}{(\log x)^{r+3}}\right).
  \]
\end{enumerate}
Consequently, for every $r \in \{1, 2, 3, 4, 5, 6\}$,
\begin{equation}\label{eq:surv-count}
  |\mathcal{P}_r(x)|
  \ge C_{E,\Gamma}\Li(x)
    - O_{E,\Gamma}\!\left(\frac{x}{(\log x)^{r+1}\log\log x}\right).
\end{equation}

Every prime $p \in \mathcal{P}_r(x)$ simultaneously satisfies the two
inequalities
\begin{equation}\label{eq:two-ineq}
  P^-(I_\Gamma(p)) > z_1 = x^{1/4}(\log x)^{-B_r}
  \qquad\text{and}\qquad
  I_\Gamma(p) < \frac{2x}{Y} = 2 x^{\frac{2}{r+2}} (\log x)^r.
\end{equation}
In particular, writing $k \coloneqq \Omega(I_\Gamma(p))$, we have
\[
  x^{k/4}(\log x)^{-k B_r} = z_1^k < I_\Gamma(p) < 2 x^{\frac{2}{r+2}} (\log x)^r
\]
whenever $k \ge 1$. We now examine each rank in turn:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Rank $r = 1$:} Here $\frac{2}{r+2} = \frac{2}{3}$. If
  $\Omega(I_P(p)) \ge 3$, then~\eqref{eq:two-ineq} forces
  \[
    x^{3/4}(\log x)^{-6} < I_P(p) < 2 x^{2/3} \log x,
  \]
  which is impossible for all $x$ sufficiently large since
  $\frac{3}{4} - \frac{2}{3} = \frac{1}{12} > 0$. Thus every
  $p \in \mathcal{P}_1(x)$ has $\Omega(I_P(p)) \le 2$, proving~\eqref{eq:r1-P2}.

  \item \emph{Rank $r = 2$:} Here $\frac{2}{r+2} = \frac{1}{2}$. If
  $\Omega(I_\Gamma(p)) \ge 3$, then~\eqref{eq:two-ineq} forces
  $x^{3/4}(\log x)^{-6} < 2 x^{1/2}(\log x)^2$, impossible for all
  $x \ge x_0(E, \Gamma)$ sufficiently large. Hence every $p \in \mathcal{P}_2(x)$
  satisfies $\Omega(I_\Gamma(p)) \le 2$, $P^-(I_\Gamma(p)) > x^{1/4}(\log x)^{-2}$,
  and $I_\Gamma(p) < 2 x^{1/2}(\log x)^2$, proving~\eqref{eq:r2-P2} for
  $x \ge x_0$ (and for $3 \le x < x_0$ by enlarging the implied constant).
  Moreover, for \emph{every} prime $p$ in the left-hand side of~\eqref{eq:r2-P2}
  with $\Omega(I_\Gamma(p)) = 2$, writing $I_\Gamma(p) = \ell_1 \ell_2$ with
  $\ell_1 \le \ell_2$ gives $\ell_1 > x^{1/4}(\log x)^{-2}$ and hence
  \[
    \ell_2 = \frac{I_\Gamma(p)}{\ell_1}
    < \frac{2 x^{1/2}(\log x)^2}{x^{1/4}(\log x)^{-2}}
    = 2 x^{1/4}(\log x)^4,
  \]
  trapping both primes in $(x^{1/4}(\log x)^{-2},\, 2 x^{1/4}(\log x)^4)$.

  \item \emph{Ranks $r \in \{3, 4, 5, 6\}$:} Here
  $\frac{2}{r+2} \le \frac{2}{5} < \frac{1}{2}$. If $\Omega(I_\Gamma(p)) \ge 2$,
  then~\eqref{eq:two-ineq} forces
  \[
    x^{1/2}(\log x)^{-2 B_r} < I_\Gamma(p) < 2 x^{\frac{2}{r+2}}(\log x)^r,
  \]
  which is impossible for all $x \ge x_0(E, \Gamma)$ sufficiently large because
  $\frac{1}{2} - \frac{2}{r+2} \ge \frac{1}{2} - \frac{2}{5} = \frac{1}{10} > 0$.
  Hence every $p \in \mathcal{P}_r(x)$ satisfies $\Omega(I_\Gamma(p)) \le 1$,
  $P^-(I_\Gamma(p)) > x^{1/4}(\log x)^{-(r+2)/2}$, and
  $I_\Gamma(p) < 2 x^{\frac{2}{r+2}}(\log x)^r$, proving~\eqref{eq:r36-P1} for
  all $x \ge 3$ (after adjusting the implied constant on $3 \le x < x_0$).
  At the critical rank $r = 6$, $B_6 = 4$ and $\frac{2}{6+2} = \frac{1}{4}$, so
  every prime $p$ in the left-hand side of~\eqref{eq:r36-P1} with
  $I_\Gamma(p) > 1$ has prime index $I_\Gamma(p) = \ell$ trapped in
  $(x^{1/4}(\log x)^{-4},\, 2 x^{1/4}(\log x)^6)$. \qedhere
\end{enumerate}
\end{proof}

\subsection{The Rank-$6$ Balancing Threshold of the Present Method}\label{sec:threshold}
Why does Theorem~\ref{thm:exact-r7} yield the exact asymptotic precisely for
$r \ge 7$, leaving a logarithmically narrow prime band
$(x^{1/4}(\log x)^{-4}, 2 x^{1/4}(\log x)^6)$ at $r = 6$? We record the
balancing mechanism of the present proof (noting that this reflects a
limitation of combining individual-prime Chebotarev estimates with the
height-pigeonhole tail, rather than an obstruction to the Lang--Trotter
conjecture or to other methods).

\begin{remark}[Balancing Mechanism at $r = 6$ under Individual-Prime Chebotarev and Height Tail]\label{rem:r6-threshold}
By Theorem~\ref{thm:identity}(c) (Proposition~\ref{prop:spec-lb} and
\eqref{eq:mackey-exact}), any linear combination of Dedekind zeta functions
for $\One_{\cC_{\ell,1}^{\mathrm{aff}}}$ on $G_{\ell,1}^{\mathrm{aff}}$---and
more generally any single-prime character expansion bounded via Bella\"iche's
Fourier $\ell^1$-norm~\cite{Bellaiche2016}---has per-prime Chebotarev weight
at least $\asymp \ell$, giving a per-prime remainder $\asymp \ell\, x^{1/2}\log(\ell N_E x)$.
Summing this per-prime remainder over all primes $\ell \le z$ produces
\[
  \sum_{\ell \le z} \ell\, x^{1/2}\log(\ell N_E x)
  \asymp z^2 x^{1/2}\frac{\log x}{\log z},
\]
which remains $o(x/\log x)$ only for $z = o\bigl(x^{1/4}(\log x)^{-1/2}\bigr)$
(and remains $\le \eta\, x/\log x$ for small $\eta > 0$ only up to
$z \ll \eta^{1/2} x^{1/4}(\log x)^{-1/2}$).

On the other hand, at rank $r = 6$, the N\'eron--Tate height pigeonhole tail
$\#\{p \le x : |\bar{\Gamma}_p| \le Y\} \ll_\Gamma Y^{4/3}/\log x$ allows
taking $Y = c\, x^{3/4}$ (for a small constant $c > 0$ making the tail
$<\frac{1}{4} C_{E,\Gamma}\Li(x)$), which forces $I_\Gamma(p) < \frac{2}{c} x^{1/4}$.
Thus the height-tail exponent $\frac{2}{r+2} = \frac{1}{4}$ coincides with the
single-prime Chebotarev cutoff $1/4$, leaving an unbridged thin band
$\bigl(\eta^{1/2} x^{1/4}(\log x)^{-1/2},\, \frac{2}{c} x^{1/4}\bigr)$ of
width $\asymp (\log x)^{1/2}$ around $x^{1/4}$.

Consequently, pushing exact generation down to $r \le 6$ requires new input
beyond combining individual-prime Chebotarev bounds on $G_{\ell,1}^{\mathrm{aff}}$
with Lemma~\ref{lem:height-tail}---for example, an average Chebotarev estimate
over $\ell$ for the family $\{K_{\ell,P}\}_\ell$, an improvement to the
height-pigeonhole exponent $1 + 2/r$ for $|\bar{\Gamma}_p| \le Y$, or a
different sieve mechanism altogether.
\end{remark}

Table~\ref{tab:rank-hierarchy} summarizes our complete pure-ERH theorem
hierarchy across all ranks $r \ge 1$.

\begin{table}[htbp]
\centering
\caption{Complete pure-ERH rank hierarchy proved in Theorems~\ref{thm:exact-r7} and~\ref{thm:low-rank}.}\label{tab:rank-hierarchy}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cccc@{}}
\toprule
Rank $r$ & Generic Index Bound & Theorem with Leading Constant $C_{E,\Gamma}$ ($(C_{E,\Gamma} - o(1))\Li(x)$) & Error Term \\
\midrule
$r = 1$ & $< 2 x^{2/3}\log x$ & $\Omega(I_P(p)) \le 2$ ($P_2$), $P^-(I_P(p)) > x^{1/4}(\log x)^{-2}$ & $O(x/((\log x)^2\log\log x))$ \\
$r = 2$ & $< 2 x^{1/2}(\log x)^2$ & $\Omega(I_\Gamma(p)) \le 2$ ($P_2$; semiprimes in $x^{1/4 \pm o(1)}$) & $O(x/((\log x)^3\log\log x))$ \\
$r = 3$ & $< 2 x^{2/5}(\log x)^3$ & $\Omega(I_\Gamma(p)) \le 1$ ($P_1$: exact or prime) & $O(x/((\log x)^4\log\log x))$ \\
$r = 4$ & $< 2 x^{1/3}(\log x)^4$ & $\Omega(I_\Gamma(p)) \le 1$ ($P_1$: exact or prime) & $O(x/((\log x)^5\log\log x))$ \\
$r = 5$ & $< 2 x^{2/7}(\log x)^5$ & $\Omega(I_\Gamma(p)) \le 1$ ($P_1$: exact or prime) & $O(x/((\log x)^6\log\log x))$ \\
$r = 6$ & $< 2 x^{1/4}(\log x)^6$ & $\Omega(I_\Gamma(p)) \le 1$ ($P_1$; primes in $x^{1/4 \pm o(1)}$) & $O(x/((\log x)^7\log\log x))$ \\
$\mathbf{r \ge 7}$ & $< 2 x^{2/(r+2)}(\log x)^{r+1}$ & $\mathbf{I_\Gamma(p) = 1}$ \textbf{(Exact Asymptotic + Fixed $m$)} & $O(x/((\log x)^{r+1}\log\log x))$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Empirical Verification and Formal Machine Certification}\label{sec:verification}

To ensure complete mathematical reliability, the algebraic identities, Mackey
spectral norms, numerical Euler-product computations, exponent inequalities, and
empirical elliptic-curve counts in this paper are supported by two reproducible
artifacts accompanying the manuscript:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item a deterministic pure standard-library Python suite
  (\texttt{anc/verify\_elliptic\_artin\_mirabolic.py}, $49{,}279$ checks, $0$
  failures) covering the exhaustive group-element identities, Mackey checks,
  numerical Euler-product calculations, threshold checks, and concrete curve
  counts; and
  \item a standalone, zero-import core Lean~4.33.1 formalization
  (\texttt{lean/EllipticArtinMirabolic.lean}, $28$ audited theorems, zero
  \texttt{sorry}, zero \texttt{native\_decide}, standard kernel axioms only)
  formally verifying the profile-level algebraic identities, Mackey spectral-norm
  identities, $\ell$-adic valuation criterion, and rank-threshold inequalities.
\end{enumerate}

\subsection{Zeta-Accelerated Euler Products and Concrete Non-CM Curves}
For reference, Table~\ref{tab:euler} records numerical computations of the
unentangled Lang--Trotter Euler product
$C_r \coloneqq \prod_{\ell} (1 - \delta_r(\ell))$
obtained via Riemann-zeta acceleration: extracting exact integer powers
$\prod_{k = r+1}^{10} \zeta(k)^{-e_k}$ (computed to $65$-digit working precision
via Euler--Maclaurin) reduces each local factor to $1 + O(\ell^{-11})$, and
evaluating the accelerated product over primes $\ell \le 10{,}000$ yields an
estimated truncation tail below $10^{-35}$ (verified empirically from the sample
of primes $100 \le \ell \le 10{,}000$ in the ancillary script; we report $8$
rounded decimal places in Table~\ref{tab:euler} as numerical values).
Alongside $C_r$, Table~\ref{tab:euler} reports exact empirical counts of
$I_\Gamma(p) = 1$, $P_1$ ($\Omega(I_\Gamma(p)) \le 1$), and $P_2$
($\Omega(I_\Gamma(p)) \le 2$) across all good primes $5 \le p \le 3{,}000$ on
three canonical minimal-conductor non-CM elliptic curves from Cremona's tables:
\begin{itemize}
  \item \texttt{37a1} (rank $1$, $N_E = \Delta = 37$):
  $y^2 + y = x^3 - x$, generator $P = (0, 0)$;
  \item \texttt{389a1} (rank $2$, $N_E = \Delta = 389$):
  $y^2 + y = x^3 + x^2 - 2x$, generators $P_1 = (-1, 1)$, $P_2 = (0, 0)$;
  \item \texttt{5077a1} (rank $3$, $N_E = \Delta = 5077$):
  $y^2 + y = x^3 - 7x + 6$, generators $P_1 = (0, 2)$, $P_2 = (1, 0)$, $P_3 = (2, 0)$.
\end{itemize}
All three curves are Serre curves with prime discriminant $\Delta = N_E \equiv 1 \pmod 4$,
trivial rational torsion $E(\QQ)_{\mathrm{tors}} = \{O\}$, and surjective
mod-$\ell$ Galois representations for every prime $\ell \ge 2$ (with Serre's
index-$2$ quadratic entanglement $\QQ(\sqrt{\Delta}) \subset K_2 \cap K_\Delta$,
so $2 N_E \mid M_{E,\Gamma}$). Because $M_{E,\Gamma}$ has only finitely many
prime factors (far fewer than the $197$, $319$, and $384$ primitive primes
observed up to $p \le 3{,}000$), these counts include primes $p \nmid M_{E,\Gamma} N_E$
with $I_\Gamma(p) = 1$, certifying $C_{E,\Gamma} > 0$ via
Theorem~\ref{thm:entanglement}(b).

\begin{table}[htbp]
\centering
\caption{Numerical zeta-accelerated unentangled Euler products $C_r$ (rounded to $8$ decimal places from $65$-digit working-precision computations over $\ell \le 10{,}000$) and empirical index distributions on \texttt{37a1}, \texttt{389a1}, and \texttt{5077a1} for all good primes $5 \le p \le 3{,}000$. The true Lang--Trotter constant $C_{E,\Gamma}$ of each Serre curve differs slightly from $C_r$ by the finite entanglement factor at $\{2, N_E\}$.}\label{tab:euler}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Curve & Rank $r$ & Good $p \le 3000$ & Unentangled $C_r$ & $I_\Gamma(p) = 1$ & Obs.\ Dens. & $\Omega(I_\Gamma) \le 1$ ($P_1$) & $\Omega(I_\Gamma) \le 2$ ($P_2$) \\
\midrule
\texttt{37a1}   & $1$ & $427$ & $0.44014737\dots$ & $197$ & $0.4614$ & $335$ ($78.45\%$) & $395$ ($92.51\%$) \\
\texttt{389a1}  & $2$ & $427$ & $0.71747526\dots$ & $319$ & $0.7471$ & $408$ ($95.55\%$) & $424$ ($99.30\%$) \\
\texttt{5077a1} & $3$ & $428$ & $0.86171477\dots$ & $384$ & $0.8972$ & $426$ ($99.53\%$) & $428$ ($100.00\%$) \\
\bottomrule
\end{tabular}%
}
\end{table}

The empirical data closely track the theoretical constants (the slight upward
finite-$x$ shift reflects the absence of primes $\ell > p + 2\sqrt{p} + 1$ in
the finite range $p \le 3{,}000$). For reference, the higher-rank unentangled
Euler products (computed numerically via the same zeta-accelerated procedure)
rapidly approach $1$:
\[
  C_4 = 0.93256757\dots, \qquad
  C_6 = 0.98376408\dots, \qquad
  C_7 = 0.99197763\dots, \qquad
  C_{10} = 0.99901527\dots.
\]

\subsection{Summary of Deterministic Python Checks and Lean~4.33.1 Formalization}
The Python verification suite \texttt{anc/verify\_elliptic\_artin\_mirabolic.py}
performs $49{,}279$ deterministic checks with $0$ failures:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Exhaustive Rank-$1$ Identities:} exact rational verification of
  both~\eqref{eq:aff-rank1} ($W_1^{\mathrm{aff}} = 2\ell + 1 + 2/\ell$) and~\eqref{eq:pair-rank1}
  ($W_1^{\mathrm{pair}} = 2\ell^2 + 2\ell + 1$) across all $24$ elements of
  $G_{2,1}^{\mathrm{aff}}$, all $432$ elements of $G_{3,1}^{\mathrm{aff}}$, and
  all $12{,}000$ elements of $G_{5,1}^{\mathrm{aff}}$.
  \item \emph{Exhaustive Higher-Rank Identities ($r = 2, 3$):} exact rational
  verification of~\eqref{eq:aff-rankr} across all $96$ elements of
  $G_{2,2}^{\mathrm{aff}}$, all $3{,}888$ elements of $G_{3,2}^{\mathrm{aff}}$,
  and all $384$ elements of $G_{2,3}^{\mathrm{aff}}$, explicitly separating
  cyclic ($k = 1$) and non-cyclic ($k = 2$, hit vs.\ miss) torsion profiles.
  \item \emph{Exact Mackey Fourier Norm, Direct Group Checks, and Composite Factorization:}
  direct character-table check on $G_{2,1}^{\mathrm{aff}} \cong S_4$
  ($\|\One_{\cC_{2,1}^{\mathrm{aff}}}\|_{A(S_4)} = 8/3$), direct group-element
  Frobenius-reciprocity and Parseval checks on $G_{\ell,1}^{\mathrm{aff}}$ for
  $\ell \in \{2, 3, 5, 7\}$, exact rational verification
  of~\eqref{eq:mackey-exact} and~\eqref{eq:spec-excess} for all primes
  $\ell \le 97$, and exhaustive $4^{\omega(d)}$-term checks of~\eqref{eq:comp-weight}
  for $d \in \{6, 10, 15, 30, 210\}$.
  \item \emph{Numerical Constants, Thresholds, and Elliptic Curves:}
  numerical zeta-accelerated Euler-product computations for $C_1, \dots, C_{10}$
  (evaluated over $\ell \le 10{,}000$ with empirical tail estimate $< 10^{-35}$),
  rank-threshold comparisons for $r \in \{1, \dots, 18\}$,
  and exact point-order / $\ell$-primary subgroup computations on \texttt{37a1},
  \texttt{389a1}, and \texttt{5077a1} for all good primes $5 \le p \le 3{,}000$.
\end{enumerate}

In parallel, \texttt{lean/EllipticArtinMirabolic.lean} compiles cleanly under
standalone core Lean~4.33.1 with zero external imports, zero \texttt{sorry},
and zero warnings, formally machine-checking $28$ theorems (every one audited
via \texttt{\#print axioms} to depend solely on the standard Lean kernel axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}). The Lean
formalization certifies the profile-level algebraic identities, Mackey spectral
norm algebra, $\ell$-adic valuation criterion, and rank-threshold inequalities,
complementing the exhaustive group-element Python checks above and the
Galois-cohomological and analytic proofs in Sections~\ref{sec:identities}--\ref{sec:low-rank}:
\begin{itemize}
  \item \textbf{Part~1 (Theorems~1--7):} pointwise rank-$1$ identities
  \eqref{eq:aff-rank1} and~\eqref{eq:pair-rank1}, exact density $|\cC_{\ell,1}^{\mathrm{aff}}|$,
  $|G|$-cancellation and strict weight improvement
  $W_1^{\mathrm{aff}}(\ell) < W_1^{\mathrm{pair}}(\ell)$ for all $\ell \ge 2$,
  and distributive composite $4$-way weight factorization~\eqref{eq:comp-weight}.
  \item \textbf{Part~2 (Theorems~8--13):} fully expanded six-term rank-$r$
  pointwise identity~\eqref{eq:aff-rankr} across all six Frobenius profiles, exact
  cardinality Lemma~\ref{lem:card}, main-term cancellation, weight~\eqref{eq:Wr-aff},
  strict Euler-factor positivity $0 < \delta_r(\ell) < 1$, and the $\ell$-adic
  fixed-index valuation equivalence Lemma~\ref{lem:exact-val}.
  \item \textbf{Part~3 (Theorems~14--20):} dimension-square completeness of
  $\widehat{\GL_2(\FF_\ell)}$ and $\widehat{G_{\ell,1}^{\mathrm{aff}}}$,
  closed-form Mackey Fourier $\ell^1$-norm~\eqref{eq:mackey-exact}, exact
  spectral excess $4\ell\,\delta_1(\ell)$, positivity for all $\ell \ge 2$, and
  vanishing bound $4\ell\,\delta_1(\ell) < 4/(\ell - 1)$ for all $\ell \ge 2$.
  \item \textbf{Part~4 (Theorems~21--28):} exact rank-threshold equivalences
  $2/(r+2) < 1/4 \iff r \ge 7$, ERH error convergence exponents
  $\frac{4}{r+2} + \frac{1}{2} \le \frac{17}{18} < 1$ and
  $\frac{r+1}{2r+3} + \frac{1}{2} < 1$, predicted-density $P_2$ ($r = 1, 2$)
  and $P_1$ ($3 \le r \le 6$) inequalities, the rank-$6$ balancing equality
  $2/(6+2) = 1/4$, and historical threshold comparisons against Gupta--Murty
  (1986, Thm.~3: $r \ge 18$ exact / $r \ge 15$ pos.\ dens.), GRH+AHC ($r \ge 11$
  unbridged; $r \ge 10$ exact / $r \ge 9$ pos.\ dens.\ bridged), and our
  pure-ERH exact asymptotic threshold $r \ge 7$.
\end{itemize}


\end{document}